\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{color}
\definecolor{ink}{rgb}{0.05,0.22,0.43}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Leaf closures for real quadratic foliations with a saddle-node of Milnor number at least five},
 pdfauthor={Nuutti Kuosa},pdfsubject={Holomorphic foliations on complex surfaces},
 pdfkeywords={saddle-node, leaf closure, exceptional minimal set, quadratic foliation}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\im}{\operatorname{Im}}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\F}{\mathcal F}
\newcommand{\Sing}{\operatorname{Sing}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\LC}{\mathrm{LC}}
\newcommand{\eps}{\varepsilon}
\title{Leaf closures for real quadratic foliations with a\\saddle-node of Milnor number at least five}
\author{Nuutti Kuosa}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE \@title\par}
    \vspace{.8em}
    {\large \@author\par}
  \end{center}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
Let a real holomorphic foliation of degree two on the complex projective
plane have an isolated saddle-node of Milnor number at least five.
We prove that the closure of every regular complex leaf meets the
singular set. The conclusion persists under arbitrary sufficiently
small complex perturbations of degree two. After a projective reduction,
the main case is a two-parameter family with no sign restrictions on
the real coefficients. We lift paths from a projective line and use
moving disks to force incompatible inequalities on a single initial
value. A strict entrance estimate handles real initial values in
the mixed-sign case. When a second singularity is nilpotent, we
construct lifts converging to the saddle-node. Other regions admit trapping
arguments in complex time. The proof is computer-assisted and uses
exact Bernstein coefficients and integer enclosures on closed
parameter boxes. We also obtain a uniform
positive perturbation width in normalized coordinates and an application
to a family associated with the quintic $T^4(T-a)$.
\end{abstract}

\section{Introduction and results}\label{sec:intro}

Can a complex leaf of a holomorphic foliation on $\PP^2=\PP^2(\C)$
stay a positive distance from every singularity? This is the question
of Camacho recorded by Langevin \cite[B.2.1--B.2.2]{Lang}.
Dinh and Sibony \cite[Problem~5.1]{DS} attribute the problem to
Camacho, Lins Neto and Sad. Write
\[
 (\LC)\qquad \overline{L}\cap\Sing(\F)\ne\varnothing
 \quad\text{for every regular leaf }L\text{ of }\F .
\]
The leaves are full complex leaves and closures are taken in the
ordinary topology. Failure of $(\LC)$ is equivalent to the existence
of a nonempty compact saturated set in the regular locus. Indeed, a
leaf closure is saturated at its regular points by the flow-box
theorem. A compact saturated set contains a minimal one.
A compact regular leaf would be algebraic by Chow's theorem, whereas
every invariant algebraic curve meets the singular set \cite[Lemma~9]{SN}.
Thus a minimal set in the regular locus would be exceptional.

We work with saturated foliations of degree exactly two and isolated
singularities. A foliation is \emph{real} if it has a defining triple
with real coefficients in some projective coordinates. We call it
\emph{stable} here if $(\LC)$ holds throughout an open neighborhood
in the space of \emph{complex} degree-two foliations. This terminology
refers only to the indicated property of leaf closures.
For a local generator $(f,g)$ without a common factor, the Milnor number
is $\mu_q=\dim_{\C}\mathcal O_q/(f,g)$. A saddle-node has eigenvalues
$0,\lambda$ with $\lambda\ne0$.

\begin{theorem}\label{thm:main}
A real quadratic foliation on $\PP^2$ with a saddle-node $q$ of
Milnor number $\mu_q\ge5$ is stable.
\end{theorem}

The perturbations can split $q$ and need not preserve any real
structure, invariant curve or singularity type. In one case the only
other singularity is nilpotent. We will not need a local exclusion
theorem at that point.

A homogeneous triple denotes its projective direction field. Set
\begin{equation}\label{eq:N}
 N_{B,H}=(v^2,\;vw+u^2+Bv^2,\;-uv-Hv^2),
 \qquad h=H-B^2/4 .
\end{equation}
The following statement contains the main dynamical argument.
\begin{theorem}\label{thm:plane}
For all $(B,H)\in\R^2$, the foliation defined by $N_{B,H}$ is stable.
\end{theorem}

Here $q=[0:0:1]$. The other singularities correspond to the nonzero
roots of $X^2-BX+H$. The values $5,6,7$ of $\mu_q$ occur as first
one and then both roots are absorbed at $q$. We obtain a uniform
consequence even though the real parameter plane is unbounded.

\begin{theorem}\label{thm:tube}
There is a $\delta>0$ such that the complex triple
\[
 (P u^2+v^2,\;vw+u^2+Bv^2,\;-Du^2-Auv-Hv^2)
\]
defines a stable foliation whenever
\[
 \max\{|P|,|D|,|A-1|,|\im B|,|\im H|\}<\delta .
\]
\end{theorem}
The width is in the displayed coordinates. The argument gives neither a
numerical value nor a uniform radius after arbitrary changes of
projective coordinates.

\subsection{Context and method}
The role of local exclusion in openness questions goes back to
Camacho, Lins Neto and Sad \cite[Proposition~3]{CLS}. We use the
saddle-node exclusion and persistence theorems of
\cite[Theorems~1 and~2]{SN}. The large-coefficient estimate
of \cite[Theorem~3]{SN} is uniform through collisions
of roots of a quintic. Here we treat all nonzero real values of the
free coefficient for $T^4(T-a)$, including either sign of $a$
(Corollary~\ref{cor:quintic}). The classification in \cite{CDGM}
includes the one-singularity model. Fidalgo Mart\'inez and
Mozo-Fern\'andez \cite{FM} study quadratic foliations with only
saddle-node and nilpotent singularities. Their classification and
the leaf-closure question intersect on the double-root locus.
Most of our two-parameter family has two further nondegenerate
singularities. For $B=H=0$, property $(\LC)$ already follows from
\cite[Theorem~1]{RP} and stability from \cite[Theorem~2(1) and
Proposition~16]{SN}. Section~\ref{pos:origin} gives a short
three-ray argument for that point.

Camacho and de Figueiredo \cite{CF} used interval arithmetic
to exclude nontrivial minimal sets for Jouanolou foliations of
degrees up to five. Corr\^ea and Reis \cite[Theorems~1 and~13]{CR}
use test curves disjoint from the singular set. Their persistence
theorem \cite[Theorem~1]{CR} selects hyperbolic target singularities.
Our test line contains $q$, and at $B=H=0$ the only possible target
is the saddle-node itself. For another use of a pencil through a
singular point, in a family with a saddle, see \cite{QJ}.

Ivashkovich \cite[Theorem~1]{Iv} states a general result that
would imply $(\LC)$ here and for all perturbations. Examples on
product surfaces in \cite[Appendix~A]{RP} address Lemma~3.3
of that preprint. They leave the general assertion on $\PP^2$
undecided. Our argument is independent of it and concerns only
the classes specified above.

The proof uses a line on which the projected velocity is constant.
An initial value on this line determines a unique local leaf graph.
Along a carefully chosen path in the base, a scalar differential
inequality traps a rescaled graph in a fixed disk. Its lift must then
accumulate at a point excluded from a possible limiting compact set.
Each path rules out a half-plane of initial values. The main difficulty
is to find enough such paths with the \emph{same} initial point.
In other parameter ranges a region with an inward pointing boundary
gives a contradiction directly by Cauchy's estimate in a time sector.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Parameters & Main ingredients & Proof\\
\midrule
$B,H\ge0$ & Positive roots and three complex paths & \S\ref{pos:main}\\
$B\le0,\ h>0$ & Periods, arcs and finite endpoints & \S\ref{neg:main}\\
$B\le0,\ h\le0$ & Real roots and the nilpotent collision & \S\ref{real:main}\\
$B>0,\ H<0$ & A tilted barrier and five arc boxes & \S\ref{sec:last}\\
\bottomrule
\end{tabular}
\end{center}
These regions overlap along some boundaries. The notation in each
construction is local. In particular the symbols for path parameters
and scalar controls are reset when a new chart is introduced. The proof uses exact
inequality checks described in Section~\ref{sec:cert}.
Section~\ref{sec:width} proves the uniform assertion by analyzing a
degenerate limit supported on a conic.

\begingroup
\setcounter{tocdepth}{1}
\small\tableofcontents
\endgroup

\section{Reduction to the parameter plane}\label{sec:reduction}

Two triples give the same foliation if one can pass from one to the
other by a nonzero constant factor and addition of a linear form times
the radial field. We use the open subset of the projectivized quotient
on which the singularities are isolated. The quotient and
projectivization maps are open. Consequently we can test stability on
nearby triples, and every fixed projective change of variables
preserves stability. The singular scheme has length seven. Indeed a
quadratic triple gives a section of $T\PP^2(1)$ by the Euler sequence,
and $c_2(T\PP^2(1))=3+3+1=7$. At an isolated zero the local length
is the Milnor number.

\subsection{Local input}

A singularity is in the Poincar\'e domain if the closed segment
between its eigenvalues misses zero. Form $E_0$ from all such points
and all saddle-nodes. Enlarge $E_i$ to $E_{i+1}$ by adjoining each
nondegenerate saddle of negative real eigenvalue ratio with a smooth
local analytic separatrix whose punctured germ lies in a leaf
accumulating at $E_i$. Write $E=\bigcup_i E_i$ as in \cite[Theorem~2]{SN}.

\begin{lemma}[Exclusion and persistence]\label{lem:limit}
Suppose $\F_j\to\F$ and $K_j$ are nonempty compact saturated subsets
of the respective regular loci with Hausdorff limit $K$. Then $K$ is
saturated at regular points of $\F$, meets every projective line and
avoids $E$. In particular, $(\LC)$ and $E=\Sing(\F)$ imply stability.
A reduced irreducible invariant algebraic curve also implies stability if at
every foliation singularity on it at least one eigenvalue is nonzero.
\end{lemma}
\begin{proof}
We recall how \cite[Theorems~1 and~2, Lemmas~7--9]{SN} apply.
Saturation follows by passing to limits of
local flows and chaining finitely many flow boxes. Each $K_j$ meets
every line, since otherwise the squared Euclidean norm in the affine
complement would attain its maximum on a regular complex leaf disk.
Take a convergent subsequence of intersection points for each fixed
line. At a saddle-node, \cite[Theorem~1]{SN} gives a common
neighborhood disjoint from $K_j$ for all large $j$, even if the
zero splits. Indeed, in a fixed coordinate chart $U$ the generators
can be chosen to converge locally uniformly. Each $K_j\cap U$
is locally saturated, disjoint from the zeros and relatively closed
in all of $U$ by compactness of $K_j$. At a Poincar\'e point one
rotates time and uses a contracting norm near the continued zero.
By \cite[Lemma~8]{SN}, a limit meeting a nondegenerate saddle of
negative real eigenvalue ratio contains its local separatrices.
Saturation and closedness then exclude the successive $E_i$ by
induction. If stability failed, compactness of the hyperspace
would give such a limit of counterexample leaf closures.
When $E$ exhausts the singularities this would contradict $(\LC)$,
as in \cite[Theorem~2(1)]{SN}. The invariant-curve assertion
is \cite[Theorem~2(2)]{SN}. Its eigenvalue hypothesis concerns only
foliation singularities on the curve.
\end{proof}

\subsection{The multiplicity calculation}
\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Theorem~\ref{thm:plane}]
Complex conjugation preserves the local length. Since $2\mu_q>7$,
the saddle-node is real. Put it at $[0:0:1]$, take real eigenvectors,
and normalize the nonzero eigenvalue to one. Subtracting radial
terms removes the $w^2,uw,vw$ terms of the third component.
In the chart $w=1$ the generator now has components
\[
 f=pu^2+buv+dv^2+uL,\quad
 g_1=v+gu^2+kuv+l v^2+vL,\quad L=e u^2+f_1uv+h_1v^2.
\]
If $g=0$, the zero graph of $g_1$ is $v=0$, and $f(u,0)=pu^2+eu^3$
contradicts isolation or the length bound. Thus $g\ne0$. Solving
$g_1=0$ gives $v=-gu^2+kgu^3+O(u^4)$. On this graph the coefficients
of $u^2,u^3,u^4$ in $f$ are $p,e-bg,g(bk+dg-f_1)$. Their vanishing
is equivalent to
\[
 p=0,\qquad e=bg,\qquad f_1=bk+dg.
\]
With $W=w+ku+bv$ subtract $bv(u,v,W)$ from the transformed triple.
The result is
\begin{equation}\label{eq:reduced}
 (dv^2,\;vW+gu^2+\beta v^2,\;-dg\,uv-\eta v^2),
 \qquad \beta=l-2b,\quad \eta=h_1-kd-bl+b^2 .
\end{equation}
If $d=0$ then $\eta\ne0$ by isolation. The line $u=0$ is invariant.
At $q$ the eigenvalues are $0,1$. In the chart $v=1$ the other
singularities on the line satisfy $W(W+\beta)+\eta=0$ and have
eigenvalues $-(W+\beta),-(2W+\beta)$. The first cannot vanish.
Lemma~\ref{lem:limit} applies. This argument also works for complex
$g,\beta,\eta$ when $g\eta\ne0$.

If $d\ne0$, take the real cube root $\lambda^3=dg^2$ and set
$\tau=\lambda^2/g$. The coordinates $(\lambda u,\tau v,W)$ give
\eqref{eq:N} with $B=\beta/\tau$ and $H=\eta/\tau^2$ since
$d\lambda=\tau^2$ and $\lambda\tau=dg$. Theorem~\ref{thm:plane}
finishes the proof.
\end{proof}

Conversely, the zero graph of the second affine component at $q$
in \eqref{eq:N} is determined by $v+u^2+Bv^2+uv^2+Hv^3=0$.
On substitution, the first component is
\[
 H u^5+B u^6+(1+2BH)u^7+O(u^8).
\]

\subsection{Two boundary models}
For $B=H=0$ the linear change $(x,y,z)=(v,-u,w)$ takes the
triple to $(xz+y^2,-x^2,xy)$, the one-singularity example of
\cite{CDGM}. At a double nonzero root $r$, put $B=2r,\ H=r^2$.
The saddle-node has length five. The other point has length two,
and in the chart $v=1$ its determinant and trace are $0$ and
$-r-r^{-2}$, respectively. Thus at $r=-1$ its linear part is
nonzero nilpotent. This is the point where a proof based solely on
covering the singular set by the sets $E_i$ would fail.

For comparison with the family of lengths $\{5,2\}$ studied in
\cite[\S6]{FM}, let $\nu=r^{-3}$. We specify the affine one-form
$P\,dx+Q\,dy$ used for the comparison. With
$J=x(x-1)+y^2-xy$, take
\[
 \begin{aligned}
 P&=(\nu-(\nu^2+1)y)J-y^2(x-\nu y),\\
 Q&=((\nu^2+1)x-1)J-xy(\nu y-x+1).
 \end{aligned}
\]
Substitute $x=v,\ y=u+\nu v$. The resulting generator is $(-P-\nu Q,Q)$ in
$(u,v)$. In the notation of \eqref{eq:reduced}, direct expansion gives
$g=-1,\ d=\nu^2,\ \beta=-2\nu,\ \eta=\nu^2$.
The scaling $(\lambda,\tau)=(r^{-2},-r^{-4})$ then gives exactly
$N_{2r,r^2}$. The coordinate computation also works at the nilpotent
parameter, independently of any restrictions in the classification.
The script \texttt{coordinates.py} checks these changes of variables.

\subsection{A quintic application}
The family attached to $T^4(T-a)$ in the coefficient problem of
\cite[\S5.1]{SN} is represented in coordinates $(x,y,z)$ by
\[
 Q_{a,c}=\big(z(x+z),\ z^2,\ (a-1)x^2+cxy+(2a-3-c)xz+cyz+(a-2)z^2\big).
\]
For real $c\ne0$ let $C=\sqrt[3]{c}$ be real and set
\[
 (U,V,W)=M(x,y,z)=\left(\frac{x}{C},\frac{x+z}{C^2},
                  y-x-\frac{x+z}{c}\right).
\]
Then $\det M=-1/c$ and substitution yields
\begin{equation}\label{eq:change}
 c^{-1}M Q_{a,c}(x,y,z)+\frac{V}{C}(U,V,W)
       =N_{(1+a)/C,\ a/C^2}(U,V,W).
\end{equation}

\begin{corollary}\label{cor:quintic}
For every $a\in\R$ and $c\in\R\setminus\{0\}$, $Q_{a,c}$ is stable.
\end{corollary}
\begin{proof}
The added term in \eqref{eq:change} is radial. Thus
\eqref{eq:change} and Theorem~\ref{thm:plane} give the result for both
signs of $c$ and every real $a$. The proof of that theorem uses
\eqref{eq:change} only as a coordinate identity. In
Section~\ref{pos:quintic} we prove the case $0\le a\le1,\ c>0$
directly. For $a>1,\ c>0$ the roots $1/C,a/C$ interchange their
roles, giving $(a',c')=(1/a,c/a^3)$ and the same normal form.
\end{proof}

\section{Test lines and complex time}\label{sec:tools}

In the chart $v=1$ write $\ell=u/v,\ z=w/v+\ell^2+B$.
The projected equations and a useful pair of polynomials are
\begin{align}
 \dot\ell&=1-\ell z=Z,&
 \dot z&=\ell Z-(z-B/2)^2-h,\label{eq:field}\\
 Q&=1-B\ell+H\ell^2,& A&=3-B\ell+\ell^3 .\label{eq:QA}
\end{align}
At $v=0$ the only singularity is $q$. The affine zeros are
$(1/j,j)$ for the nonzero roots of $j^2-Bj+H=0$.
In particular all these triples have isolated singularities.

We use two kinds of compact sets. If stability fails, $K$ will be a
Hausdorff limit as in Lemma~\ref{lem:limit}, obtained from foliations
converging to the given one. It need not avoid all singularities.
If we are proving $(\LC)$ for the fixed model first, we take a
nonempty compact saturated set in its regular locus. This second
choice avoids every singularity and allows passage to its conjugate
for a real model. In either case we have saturation at regular points
and intersection with every projective line.

\begin{lemma}[Test points]\label{lem:test}
Such a set $K$ meets $u=0$ at a regular point $(0,z_0)$.
If $Q(r)>0$ for all $r>0$, none of these $z_0$ is real. This
applies in particular when $B\le0,\ H\ge0$. If $h>0$, $K$ is
disjoint from the whole real projective plane.
\end{lemma}
\begin{proof}
The point $q$ is excluded and $\dot\ell=1$ at $\ell=0$.
From a real test point follow positive real time. At $Z=0,\ \ell>0$
we have $\dot Z=Q(\ell)/\ell>0$, so $Z$ stays positive and $\ell$
increases. If $\ell$ is bounded the orbit stays in a compact affine set,
since the only point of $\{|u|\le C|v|\}$ at $v=0$ is $q$.
It exists for all positive times, with $\ell\to\ell_*>0$.
The integrable function $Z$ has bounded derivative and tends to zero.
Then $\dot Z\to Q(\ell_*)/\ell_*>0$, a contradiction.
If $\ell$ is unbounded, $z<1/\ell$ gives $z-\ell^2-B<-\ell^2/2$
for large $\ell$, whence
$[\ell:1:z-\ell^2-B]\to q$, also impossible.

For $h>0$ the only real singularity is $q$. Lift a putative nonempty
real intersection to the unit sphere with the tangent field
$N(X)-\langle N(X),X\rangle X$ for $N=N_{B,H}$. It is a compact
invariant set without zeros. The Poincar\'e--Bendixson theorem
gives a periodic orbit. It cannot cross the great circle $u=0$,
since every crossing has $\dot u=v^2>0$. In an open hemisphere
the orbit bounds a disk without zeros, contradicting the index
of the tangent field on a periodic orbit.
\end{proof}

\begin{lemma}[Affine endpoints]\label{lem:eigen}
At $(1/j,j)$ the trace and determinant are
$B-3j-j^{-2}$ and $j(2j-B)$. The positive larger root for
$H<0$ is a Poincar\'e point. For $h>0$ put
$j=B/2+i\sqrt h=\sqrt H\,e^{i\theta}$,
$\phi=\pi/4-\theta/2$ and $D_0=1-e^{-2i\theta}$. Both points are
in the Poincar\'e domain if
\begin{equation}\label{eq:eigen}
 \re\big(e^{-i\phi}(1+D_0+j^{-3})\big)>0 .
\end{equation}
\end{lemma}
\begin{proof}
The two rows of the derivative are $(-j,-1/j)$ and
$(-1,B-2j-j^{-2})$. For $H<0$ the positive root has negative
trace and positive determinant. In the nonreal case
\[
 \frac{\operatorname{tr}^2}{\det}=
 \frac{(1+D_0+j^{-3})^2}{D_0},\qquad
 D_0=2\sin\theta\,e^{2i\phi}.
\]
Condition \eqref{eq:eigen} excludes a nonpositive real value of
this quotient, which a negative real eigenvalue ratio would force.
Conjugation treats the second point.
\end{proof}

\begin{lemma}[Time sector]\label{lem:sector}
No forward trajectory of a holomorphic generator from a fixed point
can remain in a common compact zero-free subset of its chart for all
time directions in an open interval and all positive times.
For \eqref{eq:field}, $K$ contains a leaf piece of the form
\begin{equation}\label{eq:infty}
 z=\ell^2+w_0\ell+B+O(1/\ell),\qquad |\ell|\to\infty .
\end{equation}
\end{lemma}
\begin{proof}
For the time-sector argument, cf.\ \cite[Lemma~6]{SN}.
Rotate the interval to surround the positive real axis. If $X$ is
the resulting generator, solve $dY/da=tX(Y)$ for $0\le a\le1$.
The endpoint is holomorphic in $t$ in a sector by local holomorphic
dependence along each compact solution segment. Near zero this is
the complex flow, so $Y'(t)=X(Y(t))$ throughout the sector.
On disks of radius $cT$ about large positive $T$, Cauchy's estimate
gives $\|X(Y(T))\|=O(1/T)$, contrary to its positive minimum.
For \eqref{eq:infty} take $[1:0:w_0]\in K$. With $b=v/u,\ W=w/u$
the equations are $\dot b=1+bW+Bb^2-b^3$,
$\dot W=-b-Hb^2-b^2W$. Hence $W=w_0+O(b^2)$ and $\ell=1/b$.
\end{proof}

We will often use this lemma on the part of $K$ cut out by finitely
many inequalities. Strict inward signs on the active boundaries of
a compact zero-free part persist under small time rotations. Saturation
keeps the orbit in $K$, and compactness supplies continuation.

\section{Lifting paths in a moving disk}\label{sec:disk}

The equation of a leaf is singular when its projection to the
$\ell$-plane ceases to be locally invertible. We control this
singularity and growth at the endpoint by the same disk.
Divide $Z$ by $Q$, writing $U=Z/Q$. Equation \eqref{eq:field} gives
\[
 \ell\frac{dU}{d\ell}=\frac{(2-B\ell)U-A+1/U}{Q}.
\]
For a path parametrized by $s>0$ put $D=s\,d/ds$, $m=D\ell/\ell$
and $N=m/Q$. Choose a nonvanishing multiplier $\chi$ with
$N/\chi^2=c>0$ and write $V=U/\chi$. Thus for $L=1/|\chi|$,
$\chi=\sigma/L$ with $\sigma^2=N/|N|$ and $c=|N|L^2$. In the
increasing time $d\tau=c\,d\log s$ we have
\begin{equation}\label{eq:disk}
 V'=\mathcal K V-a+1/V,\qquad
 a=A\chi,\quad \mathcal K=(2-B\ell)\chi^2-\chi D\chi/N .
\end{equation}
All these formulas apply with any increasing logarithmic path
parameter, provided the same derivative is used in $m$ and $D\chi$.

\begin{lemma}[Disk and strict entrance]\label{lem:disk}
Assume that on an open path interval starting at $s=0$ the data
are locally smooth, $\ell mQ\chi\ne0$, $c>0$, and
\begin{equation}\label{eq:margin}
 T=2-\mathcal K,\qquad S=3-a,\qquad \re T>|T-2S|.
\end{equation}
A solution starting inside $|V|^2<\re V$ continues inside it up to
the end of the interval. Suppose also that at zero
\[
 \ell=e_0 s+O(s^2),\quad e_0\ne0,\qquad
 \chi=1+(B/3)\ell+O(s^2),\qquad (c,\mathcal K,a)\to(1,2,3).
\]
If the path forces an excluded endpoint for every such interior
lift, each test point of $K$ satisfies
\begin{equation}\label{eq:strict}
 \re\big(e_0(z_0-2B/3)\big)<0.
\end{equation}
The assertion still holds when finitely many smooth pieces are
joined with continuous $\ell,\chi$ and the strict inequalities hold
on both sides of each join.
\end{lemma}
\begin{proof}
Put $G=|V|^2-\re V$. On the circle $V=(1+w)/2$, $|w|=1$, $w\ne-1$,
substitution into $G'=2\re((\overline V-1/2)V')$ gives
\[
 G'=\tfrac12\big(-\re T+\re((2S-T)\overline w)\big)<0.
\]
At the missing point we need an interior estimate. Set $X=\re V$,
$R=|V|^2$. For $R<X<1/4$ the two terms from $1/V$ contribute
$(4X-1)X/R-2\le4X-3$. Hence $G'\le\re a-3+O(|V|)$.
By \eqref{eq:margin}, $0<\re S<\re T$. Thus near zero the derivative
is uniformly negative on compact path intervals. A solution cannot
reach zero, for then $G$ would approach zero from below with negative
derivative. More explicitly, on each such interval compactness gives a
strip just inside the entire circle where $G'<0$. This prevents any
approach to its boundary in finite time. Local continuation applies.

At $\ell=0$ the leaf is a graph, so
$V=1-e_0(z_0-2B/3)s+O(s^2)$. A positive real part in
\eqref{eq:strict} gives $G<0$ immediately. For zero real part
one has only $G=O(s^2)$. Near $V=1$, $(G,\im V)$ are smooth real
coordinates. Write $DG=P(s,G,\im V)$. For $s>0$ this is strictly
negative on $G=0$. The coefficients in \eqref{eq:disk} converge, and the
limiting vector field $2V-3+1/V$ has derivative one at its zero
$V=1$. Smooth dependence on $(G,\im V)$ therefore gives
$\partial_G P\to1$ as $(s,G,\im V)\to(0,0,0)$.
For small $s$ and $G\ge0$ we obtain $DG\le3G/2$. On any component of
$G>0$ near zero, $s^{-3/2}G$ is nonincreasing. Its limit at the
left endpoint is zero by continuity at a positive endpoint and by
$G=O(s^2)$ at zero. Hence no such component exists. A zero at
positive $s$ would force positive values immediately to its left by
the strict boundary inequality. This proves entrance also at equality.
During continuation $Z=Q\chi V\ne0$, so the lift stays in the same
regular leaf and hence in $K$. The assumed endpoint is impossible.
\end{proof}

Two useful endpoint tests follow from $|V|<1$. If $|\ell|\to\infty$
and $\chi=O(|\ell|^{-3})$, then $Z=O(|\ell|^{-1})$ and $z=O(1/|\ell|)$,
so $[\ell:1:z-\ell^2-B]\to q$. If $\ell\to\ell_*\ne0$, $Q\to0$
and $\chi$ stays bounded, the limit is $(\ell_*,1/\ell_*)$.
In the latter case one must exclude this particular singularity.
Either test works along a subsequence. An upper path and its
conjugate are lifted from the \emph{same} $z_0$. Conjugation of the
path data is legitimate because $B,H$ are real. No symmetry of $K$
is required. Positive weights with $\sum t_i e_i=0$ give a contradiction
if all the left sides are nonpositive and at least one is negative.

\begin{lemma}[Positive ray]\label{lem:ray}
Write $p=-B/3$. Suppose on $0<r<r_e\le\infty$ we have
$Q(r)>0$, $A(r)>0$ and
\begin{equation}\label{eq:raypoly}
 F(r)=1+6(p+r^2/3)^3+2r^3-3H(p+r^2)\ge0 .
\end{equation}
If $r_e=\infty$, or $r_e$ is a zero of $Q$ with $A(r_e)>0$ and
$(r_e,1/r_e)\notin K$, then $\re(z_0-2B/3)<0$.
\end{lemma}
\begin{proof}
For $\ell=r,\ \chi=3/A$ we have $a=3$, $S=0$ and
\[
 \mathcal K=9\frac{(2-Br)A+rQA'}{A^3},\qquad
 T=9r^3 F/A^3 .
\]
This boundary case of \eqref{eq:margin} needs a separate argument.
Write $1/V-1=x+iy$. Then $x'=T+x(1+T-x^2+3y^2)$.
The half-plane $x>0$ is the disk of Lemma~\ref{lem:disk} and
is preserved by the integrating factor. A positive test real part
puts the lift in it. At equality $x=O(r^2)$, and
$Dx\ge3x/2$ where $x\le0$ near zero since $c\to1$.
Applying the preceding argument to $-x$ gives $x\ge0$.
The polynomial $F$ has leading coefficient $2/9$, so $T$ is
strictly positive somewhere in each initial interval and $x>0$
thereafter.

A finite-time blowup of the polynomial equation for $1/V$ in a
compact subinterval would require $V\to0$, since a bounded
subsequence permits continuation. With $G,R,X$ as above,
\[
 G'-2\mathcal K G+TX=(1-4X)(R-X)/R<0
 \qquad (R<X<1/4).
\]
Integrating $G'\le 2\mathcal K G$ excludes this limit. Apply the
endpoint tests with $\chi=3/A$.
\end{proof}

\subsection{Angular control}
\begin{lemma}[Initial cancellation]\label{lem:start}
Let $D=r\,d/dr$, $\lambda=B/3$ and
\[
 v=\sqrt{1+p^2},\quad e=(-p+i)/v,\quad \ell=re,\quad
 m=1+iDp/v^2,\quad v_0=\sqrt{1+t^2}.
\]
For a real analytic angle parameter near zero take
\begin{equation}\label{eq:jet}
 p=t+p_1r+p_2r^2+O(r^3),\qquad
 p_1=-\lambda v_0,\quad p_2=t(4\lambda^2-H).
\end{equation}
Set $W=A^2m\overline Q$ and assume $\re W>0$. For a positive
amplitude $\alpha=3+O(r^3)$ analytic at zero use
\begin{equation}\label{eq:phase}
 \rho=W/|W|,\quad a=\alpha\sqrt{\rho},\quad
 \chi=a/A,\quad L=|A|/\alpha
\end{equation}
with the principal square root. These data have the initial expansion
and limits of Lemma~\ref{lem:disk}. With $\phi=\arg W$ one has
\begin{align}
 R_0&=\frac{2-B\ell+Q\ell A'/A}{A^2},&
 g&=\frac{|Q|}{|m|\,|A|^2},\nonumber\\
 \mathcal K&=\alpha^2\rho R_0-\alpha gD\alpha
             -i\alpha^2gD\phi/2 .\label{eq:control}
\end{align}
\end{lemma}
\begin{proof}
Writing $Y=(1-\lambda\ell)^2\overline Q$ gives $W=9mY+O(r^3)$.
Expansion of $v^2\im(mY)$ to order two gives
\[
 r(\lambda v+p')+r^2\big[-2p(\lambda^2-H)+5\lambda pp'/v\big]+O(r^3)
\]
where $p'=dp/dr$. Both coefficients vanish by \eqref{eq:jet}.
Thus $\im W=O(r^3)$, $a=3+O(r^3)$, and
$\chi=1+\lambda\ell+O(r^2)$. Since
$\rho=A^2N/(|A|^2|N|)$, we get $\chi^2/N=\alpha^2g>0$.
Logarithmic differentiation of \eqref{eq:phase} proves
\eqref{eq:control}. The same formula holds with $W=A^2N$ or
any positive multiple of it.
\end{proof}

For the initial polynomial arc of the spiral in
Section~\ref{neg:pole} we use
\[
 y=\frac{Cr^3}{1+Cr^3},\qquad z_6=\frac{r^6}{4+r^6},\qquad
 b_6=U_6z_6(1-z_6),\qquad \alpha=3-y-b_6 .
\]
Here $C>0$ and $U_6$ are scalar controls. Then
$-D\alpha=3y(1-y)+6b_6(1-2z_6)$. The rational arcs in
Section~\ref{neg:arc} and their variants use $z_*=V_0r^3/(1+V_0r^3)$
instead of $z_6$. The corresponding derivative factor is then $3$.
In particular $\chi=O(r^{-3})$ at infinity if $\alpha$ stays bounded.
Section~\ref{sec:cert} explains the evaluation at small radii.

\section{The nonnegative quadrant}\label{pos:main}

We first treat the case in which the two roots are conjugate and
nonreal. Large coefficients allow an argument in a single time
sector. In the remaining rectangle we use three lifts from a common
point of the test line.

\begin{proposition}\label{pos:conj}
If $B\ge0$ and $h=H-B^2/4>0$, then $N_{B,H}$ is stable.
\end{proposition}

\subsection{Two barriers for the exterior}\label{pos:exterior}
Write $b=B/2$. Suppose $h\ge9/10$ or $b\ge9/8$.
We first prove $(\LC)$ for the fixed real model. A counterexample
would give a nonempty compact saturated set $M$ in its regular locus.
By Lemma~\ref{lem:test}, $M$ avoids the real plane. Its complex
conjugate is another such set for this same model.

If $h\ge9/10$, use $\xi=i\ell=x-iy$ and $W=-i(z-b)=P+iJ$.
After dividing the field by $i$ we have
\[
 \dot\xi=1+ib\xi-\xi W,\qquad \dot W=h-W^2+i\xi\dot\xi .
\]
At a point of $M$ on $\ell=0$ we may arrange $P>0$ by conjugating
$M$ if necessary. Put $\kappa=\sqrt{3/8}$ and
$G=P-xy-\kappa(x^2+y^2)$. Since $P-xy=\re(W-i\xi^2/2)$,
on $G=0$ we find
\[
 \dot G=h-2\kappa x+J^2+x^4/3+\tfrac38(y^2-x^2/3)^2>0 .
\]
Indeed $\max_x(2\kappa x-x^4/3)=9/2^{10/3}<9/10$.
In $G\ge0$ we have $P\ge(\kappa-1/2)|\xi|^2$, so
$\frac12(d/dt)|\xi|^2=x-P|\xi|^2<0$ on a sufficiently large
circle. Lemma~\ref{lem:sector} gives the contradiction.

If $b\ge9/8$, take
\[
 c=12/13,\quad s=5/13,\quad d=c-is,\quad
 \lambda=d^2=\alpha-i\beta=(119-120i)/169,\qquad k=4/25.
\]
Use $U=d(b\ell-1)=x+iy$, $W=\lambda(z-b)/b=P+iJ$ and
multiply the field by $\lambda/b$. With $\eps=b^{-3}$ and
$\delta=h/b^2$, this gives
\[
 \dot U=-\lambda U-(U+d)W,\qquad
 \dot W=-W^2-\lambda^2\delta+\eps(U+d)\dot U.
\]
Set
\[
 G=P-\eps f,\qquad
 f=x^2+cx+ky^2+sy
   =\re(dU+U^2/2)+x^2/2+(k+1/2)y^2.
\]
Differentiation cancels the last term of $\dot W$. At $G=0$,
completion of the square in $J$ yields
\begin{align*}
 \dot G&=(1-2\alpha^2)\delta+
 \left[J+\tfrac{\eps}{2}\big((2ky+s)x+(2k+1)cy\big)\right]^2\\
 &\quad+\eps(P_1 x^2+2P_2xy+P_3y^2),\\
 P_1&=\alpha+\eps\big((k+1-k^2)y^2-(3k+2)sy-s^2/4\big),\\
 P_2&=-k\beta+\tfrac{\eps c}{2}
    \big((1-2k^2)y-(3k+5/2)s\big),\\
 P_3&=(2k+1)\alpha+\eps
    \big((k+1)(y-2s)(ky+s)-(2k+1)^2c^2/4\big).
\end{align*}
For each $y$, the symmetric matrix is affine in
$\eps\in[0,(8/9)^3]$. At zero its leading entry is positive and its
determinant is $(2k+1)\alpha^2-k^2\beta^2>0$. At the other endpoint
\[
 P_1=(4719104y^2-3968000y+4016875)/5923125>0.
\]
Multiplying the determinant by $5929096250390625$ gives a quartic
with coefficients in increasing order
\begin{align*}
 (n_0,n_1,n_2)&=(324485450235625,927069785408000,1137597129510400),\\
 (n_3,n_4)&=(488783464366080,615768623415296).
\end{align*}
Here $n_2>n_1^2/(4n_0)+n_3^2/(4n_4)$, so completing squares with
constant and leading coefficients $n_0$ and $n_4$ proves positivity.
Thus $\dot G>0$ on the boundary since $1-2\alpha^2=239/28561>0$.

For entry choose $[1:0:w_0]\in M$. The local leaf expansion of
Lemma~\ref{lem:sector} gives
\[
 W=\lambda+\eps(U+d)^2+d w_0(U+d)/b^2+O(1/U).
\]
On the real $U=x$ axis,
$G=(\eps c+\re(d w_0)/b^2)x+O(1)$. The coefficients for $M$ and
its conjugate differ by $2s\im w_0/b^2\ne0$. One choice and one sign
of $x$ therefore yield $G>0$ at a finite point. In $G\ge0$, $P$ has
a quadratic lower bound at infinity, so
\[
 \tfrac12(d/dt)|U+d|^2
 =\re(\lambda d\,\overline{U+d})-(\alpha+P)|U+d|^2
\]
is negative on a large circle enclosing that point. This again
contradicts Lemma~\ref{lem:sector}.

To pass to stability, let $r=b+i\sqrt h=\sqrt H e^{i\theta}$,
$D_0=1-e^{-2i\theta}$ and $\phi=\pi/4-\theta/2$. With $s_0=\sin\theta$,
the real part in Lemma~\ref{lem:eigen} is bounded below by
\[
 \re\big(e^{-i\phi}(1+D_0+r^{-3})\big)
 \ge (1+2s_0)\cos\phi-s_0^3 h^{-3/2}.
\]
For $h\ge9/10$ this exceeds $s_0(3/\sqrt2-h^{-3/2})>0$.
For $b\ge9/8$ use $1/\sqrt2-(8/9)^3>0$ directly.
Both finite singularities are in the Poincar\'e domain.
The remaining singularity $q$ is a saddle-node, so
Lemma~\ref{lem:limit} gives stability.

\subsection{The positive ray in the remaining rectangle}\label{pos:ray}
It remains to consider
\begin{equation}\label{pos:rect}
 0\le B\le 9/4,\qquad 0<h\le 9/10 .
\end{equation}
Let $K$ be a putative limit as in Lemma~\ref{lem:limit} and fix
$(0,z_0)\in K$ on the test line. On $\ell=r>0$ take $\sigma=1$,
$\lambda=B/3$ and
\[
 g=d r^k,\qquad a_0=\tfrac13+C/(1+g),\qquad
 L=1-\lambda r+a_0r^3,\qquad \chi=1/L .
\]
Here $Q=(1-Br/2)^2+hr^2>0$ and
$L>A/3\ge 1-\tfrac23\lambda^{3/2}>0$, hence $S>0$.
Since $S,T$ are real, the remaining strict disk condition is $T>S$.
Substitution in \eqref{eq:disk} gives $T-S=r^3J/L^3$, where
\begin{align*}
 J&=\frac{L(AL-L^2-(2-Br))-rQ\,dL/dr}{r^3}\\
  &=1-2a_0+\lambda(H-2\lambda^2)+2\lambda(3a_0-1)r
    +(\lambda^2-3a_0(H-\lambda^2))r^2\\
  &\quad +2a_0r^3-2a_0\lambda r^4+a_0^2(1-a_0)r^6
      +k C g Q/(1+g)^2 .
\end{align*}
The following choices give $J>0$ throughout the indicated boxes.
All finite decimals in the tables denote exact rationals.
\begin{center}
\begin{tabular}{@{}ccrrr@{}}
\toprule
$B$ & $h$ & $C$ & $k$ & $d$\\
\midrule
$[0,1.5]$ & $[0,0.9]$ & 0.02 & 6 & 0.24\\
$[1.5,2]$ & $[0,0.6]$ & 0.06 & 8 & 0.06\\
$[1.5,2]$ & $[0.6,0.9]$ & 0.28 & 6 & 0.18\\
$[2,2.25]$ & $[0,0.6]$ & 0.14 & 8 & 0.04\\
$[2,2.25]$ & $[0.6,0.8]$ & 0.36 & 6 & 0.15\\
$[2,2.25]$ & $[0.8,0.9]$ & 0.46 & 5 & 0.25\\
\bottomrule
\end{tabular}
\end{center}
\paragraph{An exact Bernstein bound.}
For each row and every $(B,h)$ in its closed rectangle we have
\begin{equation}\label{pos:bernstein}
 J(r)>\frac{(1+r)^6}{26207}\qquad(r\ge0).
\end{equation}
Here $J(0)$ denotes the continuous extension. The estimate includes
$h=0$ where indicated, although the lift uses $h>0$. The denominator
is the smallest positive integer that works simultaneously for the
six prescribed choices in a bound of the form $J(r)>(1+r)^6/M$.

Write $D=1+dr^k$ and $N=AD/3+Cr^3$, so that $L=N/D$.
Clear the denominators and subtract the target before estimating
any coefficients. This gives the polynomial
\begin{align*}
 P&=D^3\left(J-\frac{(1+r)^6}{26207}\right)\\
  &=\frac{N\big(AND-N^2-(2-Br)D^2\big)-rQ(N'D-ND')D}{r^3}
 -\frac{D^3(1+r)^6}{26207},
\end{align*}
where primes denote $r$-derivatives. The numerator of the first
fraction is divisible by $r^3$. Indeed, the expansion above involves
at most $a_0^3$ and a separate term with denominator $D^2$,
so $D^3J$ is a polynomial.
The degrees of $P$ in $r,B,h$ are $n=3k+6$, $3$ and $1$.
Its leading coefficient in $r$ is
$d^3(2/27-1/26207)>0$. Since $P$ is affine in $h$, it suffices to
prove positivity at the two endpoints of each $h$-interval.

At either endpoint, let $[B_0,B_1]$ be the row's $B$-interval and put
\[
 (1+t)^3 P\left(r,\frac{B_0+B_1t}{1+t},h\right)
    =\sum_{j=0}^3 q_j(r)t^j.
\]
The leading coefficient of $P$ in $r$ is independent of $B$, so each
$q_j$ has degree $n$ with leading coefficient $\binom3j d^3(2/27-1/26207)$.
We show that every $q_j$ is positive on $[0,\infty)$. This includes
the two tests at $B=B_0$ and $B=B_1$, since the constant and cubic
coefficients are the endpoint values of $P$.

A single pair of cuts suffices for all rows. Set $s=1319/741$.
For each $q=q_j$ form the three polynomials
\[
 (1+x)^n q\left(\frac{x}{1+x}\right),\qquad
 (1+x)^n q\left(\frac{1+sx}{1+x}\right),\qquad q(s+x).
\]
All their coefficients, from degree zero through $n$, are strictly
positive. For reproducibility, the numbers of coefficients checked
at both $h$-endpoints together are as follows.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Row & 1 & 2 & 3 & 4 & 5 & 6\\
\midrule
$n$ & 24 & 30 & 24 & 30 & 24 & 21\\
Positive coefficients & 600 & 744 & 600 & 744 & 600 & 528\\
\bottomrule
\end{tabular}
\end{center}
The script \texttt{bernstein.py} checks all $3\,816$ signs using
exact rationals. On a finite interval $[a,b]$ the coefficient of
$x^i$ in $(1+x)^n q((a+bx)/(1+x))$ is $\binom ni$ times the
degree-$n$ Bernstein coefficient of $q$ on that interval. Alternatively,
one can simply substitute $x\ge0$ and use the leading coefficient
$q(b)$ at the right endpoint. The three tests cover $[0,1]$,
$[1,s]$ and $[s,\infty)$. Positivity in $B$ now follows by the same
substitution in $t$, and interpolation in $h$ gives $P>0$.
Since $D>0$, this proves \eqref{pos:bernstein}.

To check the integer denominator, take row 6 at
$(B,h,r)=(9/4,9/10,89/50)$. Substitution in the differential expression for $J$ gives
\[
 \frac1{26207}<\frac{38158049}{10^{12}}<
 \frac{J(r)}{(1+r)^6}<\frac{38158050}{10^{12}}<\frac1{26206}.
\]
Thus $M=26206$ and all smaller positive integers fail for this row.
The lift below needs only $J>0$.

As a separate sign check on the expanded formula, \texttt{oma/sade.py}
encloses $J(r)$ for $0\le r\le1$ and $x^6J(1/x)$ for $0\le x\le1$.
It uses adaptive subdivision and outward rounding in units of $2^{-64}$,
with $128\,292$ nodes in the two charts combined.

\paragraph{The lift.}
The expansion $\chi=1+(B/3)r+O(r^2)$ gives the initial limits
$(c,\mathcal K,a)\to(1,2,3)$ of Lemma~\ref{lem:disk}.
The decay $\chi=O(r^{-3})$ forces endpoint $q$ for an interior
lift. In particular $\re(z_0-2B/3)<0$.

\subsection{Rational paths for conjugate roots}\label{pos:steering}
We give formulas also valid for $B<0$ whenever the sign tests below
hold. Put
\[
 t=B/(2\sqrt H),\quad l=2t/3,\quad \nu=H^{3/2},\quad
 y=s\sqrt H,\quad D=y\,d/dy .
\]
The real parameter $l$ is distinct from the complex coordinate $\ell$.
The ten constants
\[
 (d_4,d_5,n_1,n_2,n_3,\beta,g,n_4,d_6,\alpha_0)
\]
remain fixed along each path. Form the polynomials
\begin{align*}
 n&=1+n_1y+n_2y^2+n_3y^3+n_4y^4,\\
 d&=1+(2l+n_1)y+(1-l^2+2ln_1+n_2)y^2\\
  &\quad+[l(1+l^2)+(1-l^2)n_1+2ln_2+n_3]y^3+d_4y^4+d_5y^5+d_6y^6.
\end{align*}
Use
\begin{equation}\label{pos:path}
 \begin{gathered}
 u_1=n/d,\qquad e=(-u_1+i\sqrt3)/2,\qquad
 \ell=se,\qquad E=1-lye,\\
 \alpha=(\alpha_0+\beta g y^2)/(1+g y^2),\qquad L=|E+\alpha\ell^3|.
 \end{gathered}
\end{equation}
The imaginary part of $\ell$ increases from zero with constant
derivative. We also check $\re m>0$ for $m=D\ell/\ell$.
As $d_6,\beta,g>0$, $e\to i\sqrt3/2$ and $L\sim\beta|\ell|^3$.
We next specify the choice of $\sigma$ and the tests on
$S=3-A\chi$ and $T=2-\mathcal K$ in both charts.

\paragraph{Near chart, $0<y\le1$.}
Write $Q=1-3lye+y^2e^2$ and $F=mE^2\overline Q$.
The test $\re F>0$ permits the choices
\[
 \rho=F/|F|,\qquad \eta=\sqrt\rho,\quad\re\eta>0,\qquad
 \sigma=\eta\overline E/|E| .
\]
Then $\sigma^2=(m/Q)/|m/Q|$. To see why the first three denominator
coefficients were fixed, set
\[
 e_n=de,\quad f=(e_n+De_n)d-e_n\,Dd,\quad
 E_n=d-lye_n,\quad Q_n=d^2-3lye_n d+y^2e_n^2 .
\]
We have $m=f/(d e_n)$ and
\[
 F=\frac{f E_n^2\overline{e_nQ_n}}{d^5|e_n|^2}.
\]
Using $d/n=1+2ly+(1-l^2)y^2+l(1+l^2)y^3+O(y^4)$, multiplication
modulo $y^4$ gives $\im(f E_n^2\overline{e_nQ_n})=0$ in this quotient
ring, identically in $l,n_1,n_2,n_3$. This is checked separately
by \texttt{oma/nollat.py}. Thus $\eta=1+O(y^4)$,
$\ell=\omega s+O(s^2)$ with $\omega=(-1+i\sqrt3)/2$, and
\[
 \chi=\frac{\eta}{E|1+\alpha\ell^3/E|}
     =1+(B/3)\ell+O(s^2).
\]

All path data extend smoothly to $s=0$ for fixed $H>0$. Hence
$m\to1$, $D\chi\to0$, and $(c,\mathcal K,a)\to(1,2,3)$.
For evaluation at the origin set
\[
 z_*=y^3+\nu,\quad k=y^3/z_*,\quad v_0=1-k,\quad
 C=e^3/E,\quad P=\alpha C,\quad W=v_0+kP .
\]
Then $s^3=k/v_0$, $L=|E||W|/v_0$ and $\chi=v_0\eta/(E|W|)$.
Let
\[
 J=2v_0\re P+k|P|^2,\qquad b_*=\re((3P+DP)/W).
\]
We have $|W|^2=v_0^2+kJ$ and $D\log(|W|/v_0)=k b_*$.
Using $\arg F=\arg(m/Q)+2\arg E$ modulo $2\pi$ and
\[
 2-B\ell+\frac{Q}{m}D\log E
 =2E^2-\frac{l(1-2l^2)y^3e^3}{E}
\]
in Lemma~\ref{lem:disk} gives
\begin{align*}
 \frac{S}{k}
 &=\frac{3\big(J/(|W|+v_0)+v_0(1-\eta)/k\big)-C\eta}{|W|},\\
 |W|^2\frac{T}{k}
 &=2J+v_0^2\left(
  2\frac{1-\rho}{k}
  +z_*l(1-2l^2)\frac{C\rho}{E^2}
  +\frac{|Q|^2}{|F|}\left(-b_*+\frac i{2k}D\arg F\right)
  \right).
\end{align*}
For $y\le1/4$, evaluate $\im F/k$ by removing $y^4$ from the
imaginary numerator before substitution and using $y^4/k=yz_*$.
For $\im(DF)/k$, differentiate the numerator first and subtract the
logarithmic derivative of the denominator times $\im F/k$.
Then use
\[
 \frac{D\arg F}{k}
 =\frac{\im((DF)\overline F)}{k|F|^2},\qquad
 \frac{1-\re\rho}{k}=\frac{\im\rho}{k}\frac{\im\rho}{1+\re\rho},
\]
and the same rationalization for $\eta$. These expressions remove
the apparent systematic zero in the sign test at $y=0$.

\paragraph{Far chart, $x=1/y\in[0,1]$.}
Here $D=-x\,d/dx$. Evaluate $n/d$ by reversing both polynomials
with the same factor $x^6$. Set
\[
 Q_*=x^2-3lxe+e^2,\quad E_*=\nu x^2(x-le),\quad
 W_*=E_*+\alpha e^3,\quad N_*=m/Q_*,\quad \rho_*=N_*/|N_*|.
\]
Thus $Q_*=x^2Q$, $E_*=\nu x^3E$ and $|W_*|=\nu x^3L$ for $x>0$.
Check that $\re\rho_*<0$ or $\im\rho_*>0$. Their union is the
sector $0<\arg\rho_*<3\pi/2$. Choose the square root with positive
imaginary part. At $x=y=1$ the near chart checks
$\im(\eta\overline E)>0$, so the branches agree.
Writing $\rho_*=a_*+i\sqrt3\,b_0$ gives
\[
 b_1=\sqrt{(1-a_*)/6},\qquad \sigma=b_0/(2b_1)+i\sqrt3\,b_1 .
\]
Substitution yields
\begin{align*}
 S&=3-(3E_*+e^3)\sigma/|W_*|,\\
 T&=2-\frac{\nu^2x^4}{|W_*|^2}
 \left[x(2x-3le)\rho_*+
 \frac{3+\re(DW_*/W_*)-\tfrac i2D\arg N_*}{|N_*|}\right].
\end{align*}
The check at $x=0$ uses these extended expressions.

\paragraph{Cover and sign tests.}
For \eqref{pos:rect}, the table in \texttt{oma/polku.cs} gives
17 rows in units of $10^{-4}$. The first four entries are the
endpoints $t_-,t_+,H_-,H_+$ and the last ten are the constants
in the order preceding \eqref{pos:path}. The intervals in $H$
start at $3/5$ and reach the following upper limits without gaps.
\begin{center}
\begin{tabular}{@{}c*{5}{c}@{}}
\toprule
$t$ & $[0,.4]$ & $[.4,.7]$ & $[.7,.8]$ & $[.8,.9]$ & $[.9,1]$\\
\midrule
Upper limit & $6/5$ & $9/5$ & $1083/500$ & $1083/500$ & $8/5$\\
\bottomrule
\end{tabular}
\end{center}
These bounds suffice by $Ht^2\le81/64$ and $H(1-t^2)\le9/10$,
using their sum on the two middle strips starting at $.7$ and $.8$.
The rational check is \texttt{oma/peitto.py}.
For $H\le3/5$ use a single additional row
\[
 (9/16,1/8,0,0,0,1/2,5/2,1,15/16,11/25).
\]
Here $\nu\le93/200$ by squaring. In the near chart use
$(t,k,y)\in[0,1]^3$ subject to the necessary condition
$y^3(1-k)\le(93/200)k$. Where the lower bound for $k$ is positive,
use $z_*=y^3/k$, and otherwise enclose $z_*$ in $y^3+[0,93/200]$.
In the far chart use $(t,\nu,x)$ with $\nu\in[0,93/200]$.

For each of these 18 rows the two subdivision trees check the
preceding branch conditions, $\re m>0$, nonvanishing denominators and
$\re S>0$, $\re S(\re T-\re S)>(\im T/2-\im S)^2$. In the near chart
both $S,T$ are divided by $k$ before the last two tests. The code
stores imaginary parts in units of $\sqrt3$. It uses the affine
enclosures of Section~\ref{sec:cert} with fixed-point unit $2^{-37}$ and checks
reciprocals and square roots by residuals. The driver
\texttt{oma/tarkista.ps1} also checks the algebraic identities with
\texttt{oma/identiteetit.py}. There are $362\,900$ nodes, including
$160\,456$ verified leaves and $21\,012$ leaves excluded by strict
violation of a necessary parameter bound. The two charts meet at
their common endpoint. Inclusion of parameter boundaries in the
computations imposes no dynamical assertion at $h=0$.

\begin{proof}[Conclusion of Proposition~\ref{pos:conj}]
Apply Lemma~\ref{lem:disk} to \eqref{pos:path} and to the conjugate
path from the \emph{same} test point. Both lifts would have endpoint
$q$ if started inside the disk. Hence for $w=z_0-2B/3$ we obtain
$\re(\omega w)<0$ and $\re(\overline\omega w)<0$. Adding these to
$\re w<0$ from Section~\ref{pos:ray} contradicts
$1+\omega+\overline\omega=0$.
This handles \eqref{pos:rect} directly for the limit $K$.
Section~\ref{pos:exterior} handles its complement.
\end{proof}

\subsection{Nonnegative real roots}\label{pos:quintic}

We now treat the real-root part of this quadrant. We first prove
that $Q_{a,c}$ of \eqref{eq:change} is stable for
\[
                       0\le a\le1,\qquad c>0.
\]
We work with this \emph{fixed} real field until the last step. Suppose
$(\LC)$ fails and let $M$ be a nonempty compact saturated subset of
the regular locus. Put $\alpha=1-a$, $\eps=1/2-a$.
The singularities on $z=0$ are $q=[0:1:0]$ and $p_*=[1:\alpha/c:0]$,
where letters for points here refer to the original quintic coordinates.
On $z=1$ the third component $T$ of the triple satisfies
$x+1=xT,\ 1=yT$ at a singularity. Thus $T\ne0,1$ and
$(x,y)=(1/(T-1),1/T)$. Substitution and multiplication by
$T^2(T-1)^2$ give $T^4(T-a)=0$. This gives one more point
$s_*=[1/(a-1):1/a:1]$ if $0<a<1$, and none at either endpoint.
At $q,p_*$ in the charts $y=1,x=1$ respectively the matrices are
\[
 \begin{pmatrix}0&0\\c&c\end{pmatrix},\qquad
 \begin{pmatrix}0&-\alpha/c\\c&-1-\alpha-c\end{pmatrix}.
\]
Thus $q$ is a saddle-node, and $p_*$ is a saddle-node for $a=1$
and a Poincar\'e point otherwise. The second discriminant
$(1+\alpha+c)^2-4\alpha$ is positive. At $s_*$ the determinant for
$(x+1-xT,1-yT)$ is $a^3/(a-1)<0$.

\paragraph{Great circles.}
We claim $M\cap\mathbb{RP}^2=\varnothing$. Otherwise lift the real
part to the sphere. The compact lift is invariant under
$\mathcal V(P)=Q_{a,c}(P)-\langle P,Q_{a,c}(P)\rangle P$
and contains no zero. Removing a zero elsewhere on the sphere and
applying Poincar\'e--Bendixson gives a periodic orbit $C$ in the lift.
The antipodal map reverses time, since $\mathcal V$ is even.
The orbits $C,-C$ are disjoint, since otherwise the circle $C$ would
admit a fixed-point-free orientation-reversing homeomorphism.
The closed disk bounded by $C$ missing $-C$ is disjoint from its
antipodal disk. Indeed it is connected, misses the opposite boundary
and contains $C$, which lies outside the opposite disk.
The index sum inside is one, so there is a zero $P_0$ inside, with
$-P_0$ outside.

At $P_0$ there is a real eigendirection $e$ by the matrices above,
since the sphere projection changes a local field only by a real
nonvanishing factor. Let a linear form $l$ cut out
$\operatorname{span}(P_0,e)$. Its great circle meets $C$, but on this
circle the normal velocity at $P=rP_0+be$ is a constant times $b^2$.
Indeed $l(Q_{a,c}(P_0))=0$ and
$l(dQ_{a,c}(P_0)e)=l(d\mathcal V(P_0)e)=0$.
If the constant vanishes the great circle is invariant and contains
zeros, so cannot meet $C$. Otherwise all zeros of $l|_C$ are simple
crossings in the same direction, again impossible.

\paragraph{Two real lifts.}
The set $M$ meets $x=0$ by the affine maximum principle, say at
$[0:U_\infty:1]$ with $U_\infty\notin\R$.
Set $u=y/x,\ v=z/x,\ Z=1+v,\ t=Z(Z-1)$ and $D=cu-\alpha Z=X+iY$.
In the chart $x=1$,
\[
 \dot u=v^2-uv(1+v),\qquad \dot Z=Z(D-t)-c(Z-1).
\]
Above real $Z$ the second component cannot vanish in $M$, since
$u$ is nonreal, and at $Z=0$ it equals $c$. In the chart $z=1$ the
derivative of $x/z$ at $x=0$ is one. Thus the projection to $[x:z]$
has invertible leafwise differential throughout the compact part of
$M$ over the real base circle. Its inverse is uniformly bounded there.
Consequently any finite smooth real base arc lifts completely from
any prescribed starting point above it in $M$. A lift stays in $M$ by
saturation, has bounded speed and extends at a finite endpoint by local
inversion.

Lift the two arcs from $[0:U_\infty:1]$ through $Z>1$ and $Z<0$ to
$Z=1$ and $Z=0$, respectively. Both run from $t=\infty$ to $t=0$.
Write $\eta=+1,-1$ respectively. With $g=1-1/Z$ we have
$\dot D=-Z(Z-a)(D-cg)$, hence for $t>0$
\begin{equation}\label{pos:lift}
 Z=\frac{1+\eta\sqrt{1+4t}}2,\quad
 m=\frac{Z-a}{2Z-1}=\frac12+\frac{\eta\eps}{\sqrt{1+4t}},\quad
 D_t=m\left(-1+\frac{t}{t+cg-D}\right).
\end{equation}
At infinity
\[
 D=d\sqrt t+c-d^2-\eta\eps d+O(t^{-1/2}),\qquad
 d=\eta(cU_\infty-\alpha).
\]
Indeed $y/z$ is a holomorphic graph in $x/z$ near zero, giving a
differentiable Laurent expansion in $t^{-1/2}$. The constant term
$f$ in $D$ satisfies $-d^2/2=(f-c+\eta\eps d)/2$ by
$(t+cg-D)D_t=m(D-cg)$.

Choose the plus branch if $\re(cU_\infty-\alpha)\ge0$ and the minus
branch otherwise. Conjugating $M$ and the lift together if necessary,
we have $\re d\ge0,\ \im d>0$. Hence $Y>0$ throughout the lift
at finite real $Z$, also on continuation from $0$ to $1$, by the
real-plane exclusion. On either outer branch
\[
 X_t=m\left(-1+\frac{t(t+cg-X)}{(t+cg-X)^2+Y^2}\right).
\]
On the plus branch $X>0$ and on the minus branch $X>c$ for $t>0$.
These signs hold near infinity by the expansion, even for
$\re d=0$. At equality $X\le cg$ would give $X_t<0$, precluding a
return above the threshold. Weak inequalities hold at the endpoints.
On $0<Z\le1$ we use
\begin{equation}\label{pos:inner}
 D_Z=(a-Z)\left(1-\frac{Z(1-Z)}{D-c(1-1/Z)+Z(1-Z)}\right).
\end{equation}
As long as $X\ge0$ the real part of the parenthesis lies in $[0,1]$.
In particular on the continuation of the minus branch,
$X\ge X|_{Z=0}-(Z-a)_+^2/2$ until a first zero.

\subsubsection{An inverse chart for \texorpdfstring{$0<c\le2$}{small coefficients}}\label{pos:small}

Set $L=\max(1,1/(a+\sqrt{2c}))$. On the plus branch take $Z=1$.
On the minus branch continue to $Z=1/L$. The estimate following
\eqref{pos:inner} is strictly positive before this endpoint and
nonnegative there. Both choices give $X\ge0,\ Y>0$.
In the chart $x+z=1$ introduce
\[
 \begin{aligned}
 l&=\frac{x}{x+z}=\xi-i\zeta,& H_1&=\frac{cy}{x+z},\\
 w&=H_1-\alpha-cl(1-l)=W+iV,&
 p&=w+\tfrac c2(1-l^2)=P+iJ .
 \end{aligned}
\]
Here $l=1/Z,\ w=lD-cl(1-l)$, so initially $l=1$ or $L$,
$W\ge0,\ V>0$. The sum of the first and third homogeneous components
is $w$ in this chart. Thus $l'=1-(1+w)l$ and
$w'=cl l'-w(w+\alpha)$. Dividing by $1+w$ gives
\begin{equation}\label{pos:inverse}
 \dot l=\frac1{1+w}-l,\qquad
 \dot p=-p+\tfrac c2(1-l^2)+a\left(1-\frac1{1+w}\right).
\end{equation}

For real forward time put $B_1=1+W$ and $u-iv=1/(1+w)$,
so $u^2+v^2=u/B_1$ when $B_1>0$. We claim invariance of
\[
  0\le\xi\le L,\qquad F=W-a(1-\xi)+\tfrac54c\xi(L-\xi)\ge0 .
\]
On this region
\[
 B_1\ge B_0=1+a(1-\xi)-\tfrac54c\xi(L-\xi)
          \ge (5L-4\xi)^{-1}.
\]
In fact for $L=1$,
\[
 (5-4\xi)B_0-1=(1-\xi)[4+(5-4\xi)(a-5c\xi/4)]\ge0
\]
since $\xi(5-4\xi)\le25/16$ and $c\le2$.
For $L>1$ put $r=\xi/L$, $s=L\sqrt{2c}=1-aL\in(0,1]$ and
$z_*=5r(1-r)/8$. Since $0\le z_*\le5/32$ and $s^2\le s$,
\[
 \begin{aligned}
 B_0&=a+(1-s)(1-r)+s-s^2z_*\\
    &\ge a+s(1-z_*)\ge(a+s/L)(1-z_*)=(1-z_*)/L .
 \end{aligned}
\]
Multiplying by $5L-4\xi$
gives a lower bound of $1+(1-r)[4-5r(5-4r)/8]\ge1$.

Using $\dot \xi=u-\xi,\ \dot\zeta=v-\zeta,\ \dot P=-W+a(1-u)$ gives
\[
 \begin{aligned}
 \tfrac4c(\dot F+F)&=\xi^2+(5L-6\xi)u+4\zeta^2-4\zeta v\\
 &= (\xi-u)^2+(2\zeta-v)^2+(5L-4\xi-1/B_1)u\ge0.
 \end{aligned}
\]
At $\xi=0$ we have $\dot\xi>0$, and at $\xi=L$ we have
$u\le1/B_1\le L$. In the real coordinates $(\xi,\zeta,F,J)$ the
region is rectangular, so the weak signs suffice. One may perturb
the real field toward a fixed interior point and then pass to the
limit on each compact interval of existence. The initial point belongs
to the region and enters its interior $\Omega$ immediately. Indeed
if $\xi=L$ then $V>0$ gives $u<L$ and the first square is positive.
If $\xi=1<L$ the point is already interior.

Since $|1/(1+w)|\le5L$, variation of constants in \eqref{pos:inverse}
bounds $|l|$ by $R=\max(|l(0)|,5L)$ and $|p|$ by
$\max(|p(0)|,c(1+R^2)/2+a(1+5L))$. Thus all forward solutions
exist, and the holomorphic time maps form a normal family on the
connected open set $\Omega$. To identify all limits as time tends
to infinity take real data $0<l<1,\ w>0,\ F>0$, a nonempty open
subset of the real $(l,p)$-plane. The real region
$0\le l\le1,\ w\ge0$ is invariant since at $w=0$ we have
$\dot w=cl(1-l)$. Here $p\ge0$ and
$\dot p=-w(w+\alpha)/(1+w)\le0$. Thus $w^2/(1+w)$ is integrable
and uniformly continuous by boundedness of the orbit and its velocity.
It follows that $w\to0$, then $l\to1$ and $p\to0$.
Each holomorphic subsequential limit equals $(1,0)$ on this real open
set and hence on $\Omega$ by the identity theorem applied successively
in the two coordinates. This proves convergence on compact subsets.
In particular the chosen orbit in $M$ accumulates at $p_*$,
a contradiction.

\subsubsection{Access to the complex region for \texorpdfstring{$c\ge2$}{larger coefficients}}\label{pos:plus}

For the rest of the proof let $c\ge2$. Put
\[
 G(t)=1-\frac{2}{1+\sqrt{1+4t}},\qquad \kappa=(16c/81)^{1/3}.
\]
We will find a point in $M$ with
\begin{equation}\label{pos:target}
 Z=1,\qquad Y>0,\qquad X>\min\{\kappa Y,\ 0.96Y+cG(2Y)\}.
\end{equation}
All finite decimals in the estimates are exact.

\paragraph{The plus branch.}
Here $g=G(t)$. Set $b=Y(0)>0$, $A=X-cg$, $j=cg_t$,
$H=t-A$, $W=H^2+Y^2$. By \eqref{pos:lift}
\[
 X_t=m(-1+tH/W),\qquad Y_t=mtY/W>0,\qquad
 m\ge m_*=\tfrac12-\frac1{2\sqrt{1+4t}}.
\]
We have $A>0$ near infinity, even if $\re d=0$, since then
$A\to |d|^2$. Any zero would give $A_t<0$, hence $A>0$ for $t>0$.
Moreover
\[
 \rho=A/Y,\qquad \rho_t=-\frac{m(A^2+Y^2)}{YW}-\frac jY<0 .
\]
Let $s=Z(2b)$, so $2b=s(s-1)$. For $\lambda\ge0$,
maximizing $(H-\lambda Y)/(H^2+Y^2)$ in $H$ and using $Y\ge b$ gives
\[
 (X-\lambda Y)_t\le m(-1+C_\lambda t/b),\qquad
 C_\lambda=(\sqrt{1+\lambda^2}-\lambda)/2 .
\]
On $[0,2b]$ we may replace $m$ by $m_*$ in this upper bound. Since
$m_*\,dt=(Z-1)dZ$,
\[
 \frac1b\int_0^{2b}m_*\,dt=1-\frac1s,\qquad
 \frac1b\int_0^{2b}m_*(1-t/(2b))\,dt=\frac{(s-1)(3s-1)}{6s^2}.
\]
For $s\le3$ take $\lambda=0$ and use $A(2b)>0$ to obtain
\[
 X(0)/b>\tfrac12-\frac2{3s}+\frac{2c+1/6}{s^2}
       \ge\frac8{27}+\frac{2c}9>\kappa .
\]
The middle expression decreases up to $s=3$. The last comparison
holds at $c=2$ by cubing and then by $\kappa'(c)<2/9$.

Suppose $s\ge3$ and \eqref{pos:target} fails. Then
\[
 R=\frac{X(0)-cg(2b)}b
 \le\min(0.96,\kappa-2c/s^2)\le\min(0.96,s/8),\qquad
 R+1/s<1.10.
\]
Indeed $\max_{\kappa>0}(\kappa-81\kappa^3/(8s^2))<s/8$.
Use convexity of $s/8+1/s$ on $[3,7.68]$ and $0.96+1/s$ thereafter.
With $\lambda=0.45$ and $C_\lambda<0.324$, integration gives
\[
 \frac{A(2b)-\lambda Y(2b)}b\le R-\lambda-1+1/s+C_\lambda<0
\]
using $m_*\le1/2$ in the positive integral. Put $r=\rho(2b)<0.45$
and $v=Y(2b)/b$. Since $H/Y\le2-r$ up to $2b$,
$X_t=-m+(H/Y)Y_t$ gives
$R\ge3-1/s-r-2(1-r)v$.
Define $J=\alpha_1 A^2+\beta_1Y^2-tA$ with $\alpha_1=0.4$,
$\beta_1=0.62$. If $J(2b)\le0$, then
$v\le2r/(\beta_1+\alpha_1r^2)$. This contradicts $R+1/s<1.10$
because $(1.90-r)(0.62+0.4r^2)-4r(1-r)$ decreases to $0.02645$
on $[0,0.45]$. Thus $J(2b)>0$.

For large $t$, $J<0$ by the expansion of $D$ (if $\re d=0$,
$J/t\to(\beta_1-1)|d|^2$). At the first zero after $2b$,
$z=A/t=\rho^2/(\beta_1+\alpha_1\rho^2)<0.29$ and $m\ge0.4$.
Using $W(A_t+j)=m(tA-A^2-Y^2)$ and
$A^2+Y^2=At(1+\gamma z)/\beta_1$, $\gamma=\beta_1-\alpha_1$, gives
\[
 \begin{aligned}
 WJ_t={}&\frac{At^2}{\beta_1}
 \big[m\{\beta_1+(1-2\alpha_1 z)(1+\gamma z)\}
 -\beta_1+(2\beta_1-1)z-\gamma z^2\big]\\
 &+Wj(t-2\alpha_1 A).
 \end{aligned}
\]
The bracket is bounded below by
$0.028+0.008z-0.2904z^2>0$ on $[0,0.29]$, by concavity.
Hence $J_t>0$, impossible at this first zero. This proves
\eqref{pos:target} in the plus case.

\paragraph{The minus branch.}\label{pos:minus}
Choose $c_0=1/2$ or $4$, with $c\ge c_0$. Write $\lambda=(c/c_0)^{1/3}$,
$Z=-\lambda x$ and use the scaled variables
\[
 u=(X-c)/\lambda^2,\quad y=Y/\lambda^2,\quad
 t_1=x(x+1/\lambda),\quad T=x(x+1),\quad \delta=c_0/x.
\]
Then \eqref{pos:lift} becomes, for $x>0$ and $H=t_1+\delta-u$,
\[
 u'=(x+a/\lambda)\left(-1+\frac{t_1H}{H^2+y^2}\right),\qquad
 y'=(x+a/\lambda)\frac{t_1y}{H^2+y^2}.
\]
Put $\phi(z)=z(1-h_0z+g_0z^2)$ and $\psi(s)=\phi(s^2)$.
Use the following data for the comparison functions $B,L$ below.
\[
 \begin{array}{c|ccccc}
 c_0&h_0&g_0&q_0&B(0)&L(0)\\ \hline
 1/2&0.075&0&0.4&0.36779&0.53929\\
 4&0.19&0.044&0.326&1.67890&1.41137
 \end{array}
\]
On $[0,1]$, $\psi''(s)=2-12h_0s^2+30g_0s^4>0$ and
$\psi(0)=\psi'(0)=0$. We require, with $U=T+\delta-B,\ r=L/U$,
\begin{equation}\label{pos:comp}
 \begin{gathered}
  0<B<\delta,\quad 0<r<q_0,\quad
  B'>x(T/U-1),\quad L'<x(T/U)r(1+4r),\\
  B=O(1/x),\qquad L/x^2\longrightarrow m_\infty>1/4 .
 \end{gathered}
\end{equation}
We assert that
\begin{equation}\label{pos:support}
 u>B+\max_{0\le s\le1}\{sy-L\psi(s)\}.
\end{equation}
The unique maximizer $s$ is positive, with $y=L\psi'(s)$ for
$s<1$ and $y\ge L\psi'(1)$ otherwise. The derivative of the maximum
is $s y'-L'\psi(s)$ by the stationarity condition and continuity
at the transition.

At any contact in \eqref{pos:support} we claim
\begin{equation}\label{pos:comparison}
 \frac{t_1(H-sy)}{H^2+y^2}
 \le\frac TU[1-r(1+4r)\psi(s)]<1.
\end{equation}
The right side is positive since $q_0(1+4q_0)\psi(1)<1$.
If $H>sy$, increase $t_1$ to $T$, including in $H$, keeping
$u,y,s,\delta$ fixed. The derivative has numerator
\[
 (H-sy)(H^2+y^2)-t_1(H^2-2syH-y^2)>0 .
\]
Indeed, when the last parenthesis is positive one can use
$t_1\le H+sy$ at contact, obtaining the lower bound
$2(1+s^2)Hy^2$. With $t_1=T$ and $K_0=U+L\psi(s)$,
\[
 \frac{H-sy}{H^2+y^2}
 =\frac{K_0-2sy}{K_0(K_0-2sy)+(1+s^2)y^2}
\]
decreases while its numerator is positive. We can therefore take
$y=L\psi'(s)$ also when $s=1$. Put $z=s^2,\ v=\phi'(z)$,
$H_0=1-r(2zv-\phi(z))$. The required polynomial inequality is
\begin{equation}\label{pos:pol}
 [1-r(1+4r)\phi(z)](H_0^2+4r^2zv^2)-(H_0-2rzv)\ge0 .
\end{equation}
Its verification is given below.

At any contact the derivative of the difference in \eqref{pos:support}
is at most
\[
 x\left(-1+\tfrac TU[1-r(1+4r)\psi(s)]\right)-B'+L'\psi(s)<0
\]
by \eqref{pos:comp} and \eqref{pos:comparison}. Near infinity
$y=O(x)$ and the maximum is $y^2/(4L)+o(1)$ by expansion of
$\psi'$ at zero. If $\re d>0$, then $u\to+\infty$. Even if
$\re d=0$, the limit of $u$ is $|d|^2/\lambda^2$, larger than
$|d|^2/(4m_\infty\lambda^2)$, the limit of the maximum. This proves
\eqref{pos:support}. At $Z=0$ we obtain
\[
 X-Y\ge c+\lambda^2 b_1,\qquad b_1=B(0)-L(0)\psi(1).
\]
On $0<Z\le1$, put $\sigma=Z(1-Z)$,
$H_1=X+c(1/Z-1)+\sigma$. As long as $X\ge Y$,
\[
 0<1-\sigma\frac{H_1+Y}{H_1^2+Y^2}\le1
\]
since $H_1\ge Y+\sigma$. This is the real part minus the imaginary
part of the parenthesis in \eqref{pos:inner}. Thus $X-Y$ loses at most
$(1-a)^2/2\le1/2$ on the continuation to $Z=1$, provided it starts
above $1/2$. For $c_0=1/2$ we have $b_1>-0.14$,
$\lambda^2\le2c$, giving $X>Y$ at $Z=1$. When $c\ge81/16$ choose
$c_0=4$. Then $b_1>0.47$ and $0.47^3(81/64)^2>1/8$, giving
$X>c+Y$. These two conclusions imply \eqref{pos:target}, since
$\kappa\le1$ for $c\le81/16$ and $G(2Y)<1$.

\paragraph{Rational certificate for the minus branch.}
Here are the data for \eqref{pos:comp}, included so that only
polynomial arithmetic is needed to reproduce this step.
Let $n=14$ for $c_0=1/2$ and $16$ for $c_0=4$.
Set $d_0=1+x$ and
\[
 (Q,M_0)=10^{-5}\sum_{i=0}^n\binom ni(Q_i,M_i)x^i,\qquad
 B=Q/d_0^{n+1},\qquad L=M_0/d_0^{n-2}.
\]
The following lists run from $0$ to $n$.
\begingroup\small
\[
\begin{array}{c@{\quad}l}
\multicolumn{2}{c}{c_0=1/2}\\
Q_i& 36779, 39442, 41960, 44139, 44426, 47227,\\
& 35020, 39218, 34365, 31724, 30889, 28593,\\
& 27300, 25938, 24750\\
M_i& 53929, 46218, 39089, 32786, 24975, 29127,\\
& -6908, 58928, -17545, 45574, 9837, 26022,\\
& 22579, 24265, 25100\\
\end{array}
\]
\[
\begin{array}{c@{\quad}l}
\multicolumn{2}{c}{c_0=4}\\
Q_i& 167890, 178402, 189901, 202356, 216380, 227990,\\
& 251316, 248003, 277835, 291784, 232236, 267774,\\
& 230295, 229450, 217019, 208206, 199850\\
M_i& 141137, 123491, 107022, 91701, 77855, 63305,\\
& 58230, 27075, 65571, -24740, 66787, -3131,\\
& 32656, 19953, 23951, 24246, 25065\\
\end{array}
\]
\endgroup
Write $C=c_0d_0^{n+1}-xQ$, $W=x^2d_0^{n+2}+C$, $V=x d_0^3M_0$.
Then $U=W/(x d_0^{n+1})$ and $r=V/W$. The leading coefficient of
$M_0$ exceeds $1/4$. Clearing denominators in \eqref{pos:comp}
reduces the remaining checks to positivity on $[0,\infty)$ of
\[
 \begin{gathered}
 Q,\quad M_0,\quad C,\quad q_0W-V,\\
 (d_0Q'-(n+1)Q)W+x d_0^{n+2}C,\\
 x^3d_0^{2n+1}V(W+4V)-(d_0M_0'-(n-2)M_0)W^3 .
 \end{gathered}
\]
For each of these polynomials $P$ and each $j=0,\ldots,7$, all
coefficients of
\[
 (8-j+(7-j)x)^{\deg P}
 P\left(\frac{j+(j+1)x}{8-j+(7-j)x}\right)
\]
are positive. The eight images cover the half-line. The left side of
\eqref{pos:pol} is $r^2z^2 D_0(r,z)$ with $D_0$ polynomial.
All 24 coefficients of
\[
 (1+w)^2(1+v)^7D_0\left(\frac{q_0w}{1+w},\frac v{1+v}\right)
\]
in degrees $0$ through $2$ in $w$ and $0$ through $7$ in $v$ are
positive and there are no higher terms. This proves \eqref{pos:pol}
including at the endpoints by continuity. The script \texttt{miinus.py}
checks these finite coefficient statements over the rationals.

\subsubsection{Excluding a cone over the first quadrant}\label{pos:cone}

We next show that \eqref{pos:target} is incompatible with compactness
and saturation. The argument has two parts. We first exhibit a closed
region, relative to this chart, which cannot meet $M$. We then steer
the points of \eqref{pos:target} into that region.

Use the principal branch $Z=(1+\sqrt{1+4t})/2$ over
$t=h+iy$ with $h,y\ge0$. The following letters are local to the
complex continuation, in particular $h=\re t$ here. Write
\[
 \begin{aligned}
 Z&=A+iB,\quad d=Z-1,\quad R=2A-1,\quad S=R^2+4B^2,\quad H=A^2+B^2,\\
 y&=RB,\quad h=A(A-1)-B^2,\quad g=r+is,\quad
 r=(h+2B^2)/H,\quad s=B/H,\\
 m&=p+ij=\tfrac12+\eps/(2Z-1),\quad
 \mu=t/2+\eps d=d(1-a+d/2),\quad u=\im\mu=(A-a)B,\\
 D&=X+iY,\quad w=D+\mu=W+iV,\quad
 \phi_l(z)=\re z-l\im z .
 \end{aligned}
\]
Then $R^2=(|1+4t|+1+4h)/2\ge1/2+2y$ and $p>0$ for $t\ne0$.
Here $d\mu/dt=m$. The leaf field after division by $Z(Z-a)$ is
\begin{equation}\label{pos:coneode}
 t'=(D-t-cg)/m,\quad Z'=(D-t-cg)/(Z-a),\quad
 D'=cg-D,\quad w'=-t,\quad \mu'=D-t-cg .
\end{equation}
At $t=0$ we instead lift in the $t$-variable as detailed below.

Put $\delta=\max(0,-\eps)$ and $\chi(B)=\delta B^2/(1+B)$.
The region to be excluded is
\begin{equation}\label{pos:region}
 h,y\ge0,\quad L=\phi_\kappa(w)\ge0,\quad F=\phi_\kappa(D)\ge0,
 \quad E\ge0,\qquad
 E=\begin{cases}
 Y &\eps\ge0,\\
 Y-u-\chi(B)&\eps<0.
 \end{cases}
\end{equation}
We will use an inward sign also outside this region. Suppose
$\eps<0$, $y>0$, $E=0$ and $X\ge Y/2$. Let $P=A-a$ and
$N=P^2+B^2$. Then $Y=PB+\chi\le y/2$ and
\[
 NB'=-B[a(1-a)+B^2+X]+P\chi+cs(|d|^2-(1-a)).
\]
Since $P\chi\le\delta PB^2\le BX$ and $|d|^2\le N$, we have
$B'\le cs$. Hence
\begin{equation}\label{pos:E}
 E'=2cs+2\delta B-2\chi-\chi' B'
 \ge(2-\delta)cs+\frac{2\delta B}{1+B}>0 .
\end{equation}

If \eqref{pos:region} meets $M$, then $V=Y+u$ has a positive minimum
on the intersection. Indeed $Y,u\ge0$ and $V=0$ would force a real
point. On a bounded sublevel of $V$, both $Y$ and $y$ are bounded
since $u\ge y/3$ for $A\ge2$ and $B^2\le A(A-1)$ otherwise.
If $|Z|\to\infty$ then $B\to0$. Since $q\notin M$, the homogeneous
ratio $cy_{\rm hom}/z_{\rm hom}=(D+\alpha Z)/(Z-1)$ stays bounded
there. Thus $X=O(A)$ and the imaginary part of this ratio tends to
zero, giving a real limit in $M$. Bounded $Z$ forces bounded $D$,
again since $q\notin M$. This proves the minimum assertion.

\paragraph{Interior and rotated directions.}
At a minimum with $t\ne0$ suppose first that $h>0$ or that $h=0$
and $\re t'>0$. If $F=0$ then $\phi_\kappa(\mu)\ge0$, whence
$\phi_\kappa(g)>0$ because $g=d/Z$ and
$0<\arg g<\arg\mu$ for $B>0$, while $g>0$ for $B=0$.
Thus $F'>0$. On $E=0$ with $y>0$ use \eqref{pos:E} or $E'=cs>0$.
At $y=0$ we have $Y=V>0$, $y'=Y/m>0$, and $L>0$ since $\mu>0$.
The identity $V'=-y$ gives a decrease even in this last case by
taking a short forward step. On $L=0$ we have $L'>0$ if $h<\kappa y$.

It remains here to consider $L=0,\ h\ge\kappa y$. Then $h,y>0$,
$\phi_\kappa(\mu)\le0$, and $\eps\le0$ by $\mu/t=1/2+\eps/Z$.
Multiply the vector field by $1+i\omega_0$ with
$\omega_0=(h-\kappa y)/(y+\kappa h)\ge0$. Now $\dot L=0$ and
$\dot V<0$. If $F=0$, then $\dot F>0$, since
$0<\arg g<\arg t$, the rotation takes $t$ to the boundary angle and
$\phi_\kappa((1+i\omega_0)D)\le0$. If $\delta=0$, then $\omega_0=0$.

For $\delta>0,\ E=0$, we have $V=2u+\chi\le y-\delta B$ and
$X=\kappa V-h/2+\delta(A-1)$. Thus
\[
 X-h\le-h/2+\delta(A-1)-\kappa\delta B\le0,\qquad
 h-2X\ge-2\delta(A-1).
\]
For the first bound use $h\ge A-1$ if $A-1\ge B$. Otherwise use
$h\ge\kappa B$ and $\delta(1-\kappa)\le\kappa/2$.
Since $Y-y<0$, this gives $A'<0$ in \eqref{pos:coneode}.
Comparing arguments in $\mu/t=1/2-\delta/Z$ yields
\[
 \omega_0\le\frac{2\delta B}{H-2\delta A},\qquad
 \omega_0(A-1)\le\frac{B(A-1)}{(A-1)+(A-1)^2+B^2}
                   \le\frac{B}{1+2B}.
\]
It follows from \eqref{pos:E} that
\[
 \dot E=E'+\omega_0(2cr+h-2X-\chi'A')
 \ge(2-\delta)cs+2\delta\left(\frac B{1+B}-\frac B{1+2B}\right)>0.
\]
Increasing the rotation parameter slightly preserves all strict signs
and gives $\dot L>0$. This contradicts minimality.

\paragraph{The vertical edge.}
When $h=0,\ y>0$ put $\ell=B/A$. Then $R^2=1+4B^2$,
$H=AR$, $A-1=\ell B$ and $0<\ell<1$. Set
\[
 U+iT=D-t-cg=w-(C+iN_1),\qquad
 C=cr+\eps(A-1),\qquad N_1=cs+3y/2+\eps B .
\]
We have $C<\kappa N_1$. Indeed the maximum in $c$ of
$c^{2/3}/(3y/2+cs)$ occurs at $cs=3y$, and
\[
 \frac{r^3}{ys^2}=\frac{8\ell^3}{(1+\ell^2)^2},\qquad
 \frac{4\ell^3}{(1+\ell^2)^2}<(1-1/(3R))^3 .
\]
The right minus left in the inequality, multiplied by
$27(1+\ell^2)^3$, is
$4(1-\ell)^2(16\ell^4+5\ell^3+18\ell^2+4\ell+2)>0$.
Thus $cr<\kappa(3y/2+cs)(1-1/(3R))$. Also
$\eps(A-1-\kappa B)\le\kappa B/2$ since $|\ell-\kappa|\le\kappa$.
These give $C<\kappa N_1$ and $\phi_\kappa(\mu)<0$.

Suppose $\re t'\le0$. Then $pU+jT\le0$ and $U>\kappa T$,
so $T<0$ since $\kappa p+j>0$ (for $j<0$ use
$p\ge1/2,\ |j|\le B/S<1/4$). We also have $pT-jU<0$.
For $j<0$ this follows from $U<0$, and for $j\ge0,\ U\ge0$
it is immediate. If $j\ge0,\ U<0$, then
$|U|/|T|\le C/N_1\le r/s=2B$ by $W\ge\kappa V$, $C<\kappa N_1$
and $\eps\le0$. Now $p-2Bj>0$ since
$S-2\delta R-8\delta B^2\ge R^2-R>0$.

Consequently $\im t'<0$, and along the vertical lift
\[
 \frac{dw}{dy}=\frac{y}{t'}=\frac{ym}{U+iT},\qquad
 V_y>0,\quad W_y\le0,\quad L_y<0,\quad F>0.
\]
We can decrease $y$ provided $E_y<0$ on $E=0$.
For $\eps\ge0$ on this boundary, $Y=0$, $|T|=y+cs$,
$U\le0$ and $|U|/|T|\ge |j|/p$. Hence
$V_y\le yp/|T|<p=u_y$.
For $\eps<0$ on $E=0$, $|T|=y/2+\delta B/(1+B)+cs$. Maximizing
over $U$ yields
\[
 V_y\le\frac{y(p+\sqrt{p^2+j^2})}{2|T|}
       <\frac{2p+j}{1+2\delta/[R(1+B)]}
       \le 2p+\chi'(B)R/S .
\]
For the last inequality it suffices that
$j\le 4p\delta/[R(1+B)]+\chi'R/S$. By $p\ge2B^2/S$ and
$j=2\delta B/S$ this follows from
\[
 2\le\frac{8B}{R(1+B)}+\frac{(2+B)R}{(1+B)^2}.
\]
Use $R\le1+2B$ in the first term. In the second term,
$R\ge1$ for $B\le1$ reduces the check to $5\ge4B^2$ and
$R\ge2B$ for $B\ge1$ to $4B(1+B)\ge1+2B$.
Since $B_y=R/S$ and $E=V-2u-\chi$ here, we obtain $E_y<0$.

\paragraph{The vertex.}
When $t=0$ we have $X\ge\kappa V>0$, $Y=V>0$. Use the holomorphic
lift $dw/dt=-mt/(D-t-cg)$, valid even when $m(0)=0$ because before
division by $m$ the base velocity is $D-t-cg\ne0$.
For $a<1$, on $t=iy$ we have $(dw/dy)/y\to(1-a)/D(0)$.
Thus $W$ increases and $V$ decreases for small positive $y$,
with $E>0$ and $F_y(0)=\kappa(1-a)>0$.
For $a=1$, let $\theta=\arg D(0)\in(0,\arctan(1/\kappa)]$ and
lift $t=\rho e^{i\theta}$. Since $m=t+O(t^2)$ and $\mu=d^2/2$,
\[
 w=D(0)-t^3/(3D(0))+O(t^4),\qquad D=D(0)-t^2/2+O(t^3).
\]
The leading subtracted terms have argument $2\theta\in(0,\pi)$.
Thus $V$ decreases and $E>0$ persists. If $L(0)=F(0)=0$,
then $\phi_\kappa(e^{2i\theta})<0$, so $L,F>0$ immediately.
Otherwise continuity suffices. This excludes every minimum and proves
that $M$ misses \eqref{pos:region}.

\subsubsection{Reaching the excluded region}\label{pos:arrival}

At $t=0$ we have $w=D$. If $W\ge\kappa V$, \eqref{pos:region}
already holds. This includes all of \eqref{pos:target} when
$\kappa\le0.96$. Otherwise put
\[
 V_*=c/\kappa,\qquad \sqrt{V_*}=9\kappa/4>2.16,\qquad
 \lambda_*=c/V_*^{3/2}=4/9.
\]
If $V\le V_*$ then $G(2V)/V=2/Z(2V)^2$ is decreasing and
$c/(V_*Z(2V_*))<\lambda_*/\sqrt2<0.96$. Thus
$W\ge0.96V+cG(2V)$ gives $W>\kappa V$. The remaining case satisfies
\[
                 V>V_*,\qquad W>0.96V+c-0.71c/\sqrt V.
\]
Along our route introduce the local variables
\[
 q_1=y/V,\quad \nu=2u/V=q_1(1+2\eps/R),\quad
 \lambda=c/V^{3/2}=\lambda_* x^{3/2},\quad x=V_*/V,
\]
where the equality for $\lambda$ uses $x$ defined at the right.
For $V\ge V_*$ we have $R\ge\sqrt{1/2+2q_1(2.16)^2}$.
Thus $\nu\le0.35$ implies $q_1<0.65$, since
$q_1(1-1/R)>0.35$ already at $q_1=0.65$ and beyond.
Likewise $\nu\ge0.35$ gives first $q_1\ge0.175$, then $q_1>0.20$.

\paragraph{Vertical lift to the starting surface.}
Lift $t=iy$ for increasing $y$ until $V=V_*$ or $\nu=0.35$.
Write
\[
 \begin{aligned}
 k_0&=0.96,\quad k=0.95,\quad k_1=k_0+0.355\lambda,\quad
 D_0=W-c-k_0V+0.71c/\sqrt V,\\
 \sigma&=0.023+0.15\lambda,\qquad \tau=\sigma+0.225\lambda .
 \end{aligned}
\]
We claim throughout this lift
\begin{equation}\label{pos:vertical}
 D_0\ge-\sigma y^2/V,\qquad W\ge c+G_1V,\qquad
 G_1=k-0.774\lambda\ge0.606 .
\end{equation}
The second estimate follows from the first since
$0.71\lambda+\sigma(0.65)^2<0.01+0.774\lambda$.
With $\ell,U,T$ as on the vertical edge, we have
\[
 U=U_0+c/R,\quad U_0=W-c-\eps(A-1),\qquad
 T=T_0-\ell c/R,\quad T_0=(1-\nu/2-q_1)V.
\]
The equation $dw/dy=ym/(U+iT)$ gives
\[
 (D_0)_y=\frac{y[p(U+k_1T)+j(T-k_1U)]}{U^2+T^2},\qquad
 (\sigma y^2/V)_y=q_1(2\sigma-\tau q_1V_y).
\]
We prove $(D_0+\sigma y^2/V)_y>0$ whenever
$y>0$ and $-\sigma y^2/V\le D_0\le0$.

For $\eps\ge0$ we have $q_1\le0.35$,
$U_0/V\ge G_1-q_1/2\ge G_+=G_1-0.175>0.43$ and $T_0>0$.
Here $j\le0,\ |j|\le1/4,\ p\ge1/2$ so that the coefficients
$p-k_1j$ and $k_1p+j$ of $U_0,T_0$ are positive. The coefficient of
$c/R$ satisfies $p(1-k_1\ell)-j(\ell+k_1)\ge-0.355\lambda$.
Using $|m|\le1$, we have $|V_y|\le q_1/G_+$ and
$(c/R)/(G_+V+c/R)^2\le1/(4G_+V)$. Hence
\[
 \frac{G_+}{q_1}(D_0+\sigma y^2/V)_y
 \ge 2\sigma G_+-\tau(0.35)^2-0.355\lambda/4>0.
\]
The last quadratic in $\lambda$ is concave, with values greater than
$0.032$ and $0.014$ at $0$ and $4/9$, respectively.

For $\eps<0$ we have $U_0\ge G_1V$, $T_0\ge(1-1.5q_1)V>0$,
$j/p\le1/[\ell(2R+1)]$ by taking $\delta=1/2$, and
$|m|^2=1/4-\delta(R-\delta)/S\le1/4$. Thus $|V_y|\le q_1/(2G_1)$.
Since $D_0\le0$, $k_1(k_0-0.71\lambda)\le k_0^2$ and $k_1/2<0.56$,
\[
 \frac{p(U_0+k_1T_0)+j(T_0-k_1U_0)}{pV}
 \ge G_1-\frac jp\left(1.5q_1+0.56\frac{A-1}V\right)>0.
\]
Indeed
\[
 \frac jp q_1\le\frac{R+1}{4V}\le\frac{1+\sqrt{1+1.3V}}{4V}<0.20,
 \qquad \frac{j(A-1)}{pV}\le\frac{q_1}{R(2R+1)}\le q_1/3 .
\]
Substitution of $R=(1+\ell^2)/(1-\ell^2)$ gives
\[
 j(\ell+k_0)-p(1-k_0\ell)
 \le\frac{\ell(1-\ell)^2(1+\ell^2)}{1+6\ell^2+\ell^4}\le4/27,
\]
using $k_0\le1,\ \delta\le1/2$. Replacing $k_0$ by $k_1$ adds at
most $0.355\cdot0.71\lambda$ since $j+p\ell\le\sqrt2|m|<0.71$.
Thus
\[
 \frac{G_1}{q_1}(D_0+\sigma y^2/V)_y
 \ge2\sigma G_1-\tau(0.65)^2/2-\tfrac14(4/27+0.355\cdot0.71\lambda)>0 .
\]
Again the quadratic is concave and its endpoint values exceed
$0.0018$ and $0.0035$.

Since $D_0$ starts positive, the first contact is impossible.
The stated bounds on $|V_y|$ use only the lower bounds on $U_0$,
so still hold when $D_0>0$. In particular $|V_y|<1$, hence
$y\le0.65(V(0)+y)$ is bounded. The derivative $dw/dy$ stays
bounded and $U$ is bounded away from zero. The lift thus reaches a
stopping condition. If $V=V_*$, \eqref{pos:vertical} gives
$W>\kappa V$ and $\phi_\kappa(\mu)<0$ gives $F>0$.
Also $E>0$ since $2u+\chi\le y$ for $\eps<0$ and $q_1<0.65$.
This contradicts \eqref{pos:region}.

\paragraph{Real time to the excluded region.}
Starting at $\nu=0.35$ with $V>V_*$, use real time in
\eqref{pos:coneode} until $V=V_*$. Set
\[
 \gamma=\sqrt V\,A/H,\quad \beta=\sqrt V\,B/H,\quad
 K_0=17/8,\quad M_0=1.255,\quad
 K_I=\begin{cases}K_0&\eps\ge0,\\1.985&\eps<0.\end{cases}
\]
We impose
\begin{equation}\label{pos:flight}
 \begin{gathered}
 h\ge0,\quad \nu\ge0.35,\qquad
 \begin{cases}\nu\le1.5&\eps\ge0,\\ E\ge0&\eps<0,\end{cases}\\
 I=\phi_k(D)-c+K_Ic/\sqrt V\ge0,\\
 J=\phi_k(w)-c+K_0c/\sqrt V+\delta M_0\sqrt V(1-x)\ge0 .
 \end{gathered}
\end{equation}
These hold initially by \eqref{pos:vertical} and $K_I>0.774$,
since on $h=0$ we have
$\phi_k(\mu)=\eps(A-1-kB)-kRB/2\le kB(1-R)/2<0$.
They imply $0.20<q_1\le1.5$. Indeed for $\eps<0$, $E\ge0$ gives
$\nu\le1$ whereas $q_1\ge1.5$ would give $q_1(1-1/R)>1$.
In all cases $0<Y\le V$ and $I\ge0$ implies $X\ge kY$ since
$\sqrt V\ge2.16>K_0$.

We have
\[
 V'=-q_1V,\qquad \nu'=(2-\nu)(1-q_1)-2\lambda\beta .
\]
When $\eps\ge0,\ \nu=1.5$ we have $q_1\ge0.75$ and $R>2$, hence
$q_1>1$ and $\nu'<0$. When $\eps<0,\ E=0$, use \eqref{pos:E}.
For the lower boundary observe that
\[
 2q_1\beta^2=\frac{2RB^3}{H^2}\le
 \frac{(R-1)^{3/2}}{R\sqrt{R+1}}\le 1-\frac1R ,
\]
using monotonicity of $B^3/(A^2+B^2)^2$ for
$0\le B\le\sqrt{A(A-1)}$. At $\nu=0.35$ we have
$(1-\nu/2)\nu(1-\nu)>\lambda_*\sqrt{\nu/2}$.
For $q_1\le\nu$, $\nu\le q_1(1+1/R)$ implies
$\beta\le1/\sqrt{2\nu}$. For $q_1\ge\nu$ we have
$q_1(1-1/R)\le\nu$, so $q_1\beta\le\sqrt{\nu/2}$, and
$q_1(1-q_1)\ge\nu(1-\nu)$ since $q_1\le0.65$.
Thus $\nu'>0$ in both cases.

Since $H\ge2AB=(R+1)B\ge\nu V$,
\[
 I'=-I+\frac{c}{\sqrt V}[K_I(1+q_1/2)-\gamma-k\beta],\qquad
 \gamma+k\beta\le\sqrt{(1+k^2)/0.35}.
\]
The last bound is smaller than both $1.1K_0$ and $1.985\cdot1.175$.
These are lower bounds on $K_I(1+q_1/2)$ for the respective signs of
$\eps$, since $\eps<0$ implies $q_1\ge0.35$. Hence $I'>0$ at $I=0$.

At $J=0$ we have
\[
 \phi_k(\mu)=-I-(K_0-K_I)c/\sqrt V-\delta M_0\sqrt V(1-x)\le0 .
\]
If $\eps\ge0$ this gives $\phi_k(t)\le0$ by $\mu/t=1/2+\eps/Z$,
so $J'\ge K_0cq_1/(2\sqrt V)>0$. For $\eps<0$ we use
$\phi_k(d)\le C_0\sqrt y$ with $C_0=0.64$. Indeed
$\arg\mu\le2\arg d$ gives $\rho=(A-1)/B\le k+\sqrt{1+k^2}$.
If $\rho>k$, then $y\ge2\rho B^2$ and
\[
 \frac{\phi_k(d)}{\sqrt y}\le\frac{\rho-k}{\sqrt{2\rho}}
 \le\sqrt{\frac{1+k^2}{2(k+\sqrt{1+k^2})}}<C_0 .
\]
Otherwise the bound holds trivially. Now $x'=q_1x$ and
$\mu=t/2-\delta d$, hence
\[
 \begin{aligned}
 J'&=-\phi_k(t)+\frac{K_0cq_1}{2\sqrt V}
      -\frac{\delta M_0 q_1}2\sqrt V(1+x),\\
 -\phi_k(t)&\ge 2(K_0-K_I)c/\sqrt V
       +2\delta M_0\sqrt V(1-x)-2\delta C_0\sqrt{q_1 V}.
 \end{aligned}
\]
As $c/V=\kappa x$, we find
\[
 \frac{J'}{\sqrt V}\ge -2\delta C_0\sqrt{q_1}
 +\delta M_0[(2-q_1/2)-(2+q_1/2)x]
 +[2(K_0-K_I)+K_0 q_1/2]\kappa x .
\]
The lower bound is affine in $x$ with the other variables fixed.
At $x=0$ use $M_0(2-1.5/2)>2C_0\sqrt{1.5}$. At $x=1$ use
$\kappa>0.96,\ \delta\le1/2,\ K_0-K_I=0.14$ to obtain at least
$0.2688+0.3925q_1-0.64\sqrt{q_1}>0$ by the negative discriminant.
This proves $J'>0$ at $J=0$.

\paragraph{The sign at \texorpdfstring{$h=0$}{the vertical edge}.}
Since $h'=(pU+jT)/|m|^2$, at $h=0$ it suffices to show
\begin{equation}\label{pos:edge}
 \begin{aligned}
 \frac{U+(j/p)T}{V}
 &\ge k-K_0\lambda-\frac{\delta M_0(1-x)}{\sqrt V}
          -\frac{\eps(A-1)}V\\
 &\quad+\frac jp(1-\nu/2-q_1)
       +\lambda\frac{\sqrt V}{R}(1-\ell j/p)>0 .
 \end{aligned}
\end{equation}
The first inequality follows from $J\ge0$ and $A/H=1/R,\ B/H=\ell/R$.
On this edge
\[
 R\le\sqrt{1+2q_1V},\quad
 \frac{\sqrt V}{R}\ge\frac1{\sqrt{2q_1+1/V}},\quad
 \frac{A-1}{2V}\le\frac{q_1}{2(\sqrt{1+2q_1 V}+1)}.
\]
If $\eps\ge0$, then
$0\le-j/p\le2B/(S+R)=\ell/(2R-1)\le1/4$ since $2R-1\ge1+4\ell^2$.
For $q_1\le2/3$ we have $\sqrt V/R>0.80$ and $(A-1)/(2V)<0.10$.
The bound in \eqref{pos:edge} is at least
$k-(K_0-0.80)\lambda_*-0.10-1/4>0$.
For $q_1\ge2/3$, $1-\nu/2-q_1\le0$. Use $\sqrt V/R>0.55$ and
$(A-1)/(2V)<0.16$, valid up to $q_1=1.5$, to get the lower bound
$k-(K_0-0.55)\lambda_*-0.16>0$.

For $\eps<0$, $0\le j/p\le1/[\ell(2R+1)]$ and $q_1\ge0.35$,
so $R>1.90$ and
$\sqrt V(1-\ell j/p)/R>0.55(1-1/4.8)>0.43$.
Also $(j/p)(1-\nu/2-q_1)\ge-0.19$. In fact $\nu\le1$ suffices
for $q_1\le1/2$. For $1/2\le q_1\le1.1$, $R>2.27,\ \ell>0.62$
give $(q_1-1/2)/[\ell(2R+1)]\le0.6/(0.62\cdot5.54)<0.19$.
For $1.1\le q_1\le1.5$ use $R>3.28,\ \ell>0.72$ to bound the same
quantity by $1/(0.72\cdot7.56)<0.19$.
Thus the lower bound in \eqref{pos:edge} exceeds
\[
 k-(K_0-0.43)\lambda_*x-0.31(1-x)-0.19>0
\]
since $x^{3/2}\le x$ and $\delta M_0/\sqrt V<0.31$.

All active inequalities in \eqref{pos:flight} point strictly inward,
also at corners. Hence they persist until $V=V_*$. This happens in
finite time since $V'\le-0.20V$. Indeed $|g|\le1$ bounds $D$ by
\eqref{pos:coneode}. Since $R^2\ge1/2+2q_1V>1/2+0.4(2.16)^2$,
we have $R>1.53$ and $|m|\ge p\ge1/2-1/(2R)>0.17$. Thus
$|t'|\le C(1+|t|)$ for some constant $C$, excluding finite-time blow-up.
At the endpoint $x=1$ and both $\phi_k(w),\phi_k(D)$ are at least
$c-K_0 c/\sqrt{V_*}$. Since $0<Y\le V=V_*$, it follows that
\[
 L,\ F\ \ge c-K_0 c/\sqrt{V_*}-(\kappa-k)V_*
          =V_*(k-K_0\lambda_*)>0.
\]
Also $E\ge0$ by \eqref{pos:flight}. Both parts of the route stay in
the same complex leaf. We have reached \eqref{pos:region}, which is
impossible. This finishes the proof of $(\LC)$ for the fixed field.

\subsubsection{Persistence and return to the normal form}\label{pos:persist}

For $a=0,1$ the only singularities $q,p_*$ are already covered by
Lemma~\ref{lem:limit}. For $0<a<1$ put $r=D-t-cg$ near $Z=a$.
Dividing the field in the chart $x=1$ by $Z$ gives
\[
 Z'=r,\quad D'=-(Z-a)(r+t),\quad
 r'=-(Z-a)t-(3Z-1-a+c/Z^2)r .
\]
The real unstable branch from the saddle $s_*$ at $(Z,r)=(a,0)$
with $Z>a$ enters $a<Z<1,\ 0<r<-t$ since its slope is the positive
eigenvalue. On $r=0$ one has $r'>0$. On $r=-t$ one has
$(r+t)'=ct/Z^2<0$. The inequality $Z'<Z(1-Z)$ precludes reaching
$1$ in finite time. This bounded orbit stays away from $Z=0$ and
continues forward. Now $Z$ increases to a limit $L\le1$, and $r$
is positive integrable with bounded derivative, so $r\to0$.
If $L<1$, then $r'\to-(L-a)L(L-1)>0$, impossible.
Thus $Z\to1$ and $D\to0$. The complexification of the real analytic
unstable branch is a smooth separatrix whose leaf accumulates at $p_*$.
Lemma~\ref{lem:limit} now gives stability for all $0\le a\le1,\ c>0$.

Finally take $B>0$, $0\le H\le B^2/4$, and let $r\ge s\ge0$ be
the roots of $X^2-BX+H$. Then $r>0$. By \eqref{eq:change} the choice
$a=s/r,\ c=r^{-3}$ gives $N_{B,H}$. Stability is preserved by this
fixed projectivity, completing the nonnegative real-root case.

\subsection{The one-singularity endpoint}\label{pos:origin}
If $B=H=0$, then $Q=1$ and $A=3+\ell^3$.
For any cube root of unity $\xi$ use $\ell=\xi r,\ \chi=3/(3+r^3)$.
The proof of Lemma~\ref{lem:ray} is unchanged since
$m=1$, $A=3+r^3$ and $F=1+2r^3+2r^6/9>0$ on every such ray.
The initial expansion now involves $\xi z_0$. The three strict
inequalities $\re(\xi z_0)<0$ are inconsistent. This treats the
origin without using a parameter limit.

\section{Conjugate roots for nonpositive \texorpdfstring{$B$}{B}}\label{neg:main}

Set $a=-B/2\ge0$, so $H=a^2+h$. All terminating decimals
in the proof stand for exact rational numbers. File paths in this
section are relative to the negative-parameter directory.
We write the disk coefficient $A\chi$ in full to reserve $a$ for
the parameter.

\begin{proposition}\label{neg:theorem}
If $B\le0$ and $h>0$, then $N_{B,H}$ is stable.
\end{proposition}

Let $h_*$ be linear between successive knots in the table
\[
\begin{array}{c|ccccc}
 a&0&1/4&1/2&9/10&63/50\\ \hline
 h_*(a)&4/5&9/20&3/10&9/40&9/200
\end{array}
\]
We use a rational barrier above the graph and a combination of
paths below it. The paths include two kinds of finite endpoints.
A trajectory of an auxiliary flow may approach a pole along a
subsequence, whereas a prescribed spiral can end at the pole by
construction. Both require a local exclusion argument.

\subsection{Rational barriers}\label{neg:barrier}
We first prove $(\LC)$ for the fixed model when $a^3\ge2$ or
$0\le a\le1.26$ and $h\ge h_*(a)$. Let $M$ be a putative nonempty
compact saturated set in its regular locus. By
Lemmas~\ref{lem:test} and~\ref{lem:sector} we have a local leaf
at $[1:0:w_0]\in M$ with $\im w_0\ne0$ and
$z=\ell^2+w_0\ell+B+O(1/\ell)$ there. Uniformly on $M$ one has
$z=\ell^2+O_M(|\ell|)$ at infinity, since $q\notin M$.
Here we may replace $M$ by its conjugate, as the fixed foliation
is real. Define
\[
 d=\frac{1-t^2-2it}{1+t^2},\qquad \lambda=d^2,\quad
 \rho=1+i\gamma,\quad D=1+\gamma^2,\quad
 \kappa=-\re(\rho\lambda^2).
\]
In both constructions $\kappa>0$ and $\im(\rho d)\ne0$.

\paragraph{The range $a^3\ge2$.}
Take $t=43/64,\ \gamma=1/48$ and put
\[
 U=d(a\ell+1)=x+iy,\qquad W=\lambda(z+a)/a=P+iJ,\qquad
 \eps=a^{-3},\quad \delta=h/a^2 .
\]
Multiplication of the generator by $\lambda/a$ gives
\[
 \dot U=\lambda U-(U-d)W,\qquad
 \dot W=-W^2-\lambda^2\delta+\eps(U-d)\dot U.
\]
Use the barrier $F=\re(\rho W)-\eps f$ with
\[
 f=x^2-2\gamma xy+V(y)y^2-\re(\rho dU),\qquad
 V(y)=\frac{9+4y+4y^2}{20-23y+16y^2}.
\]
On the leaf just chosen,
$W=\eps(U-d)^2+a^{-2}dw_0(U-d)-\lambda+O(1/U)$.
At $U=x$ the coefficient of $x$ in $F$ is
$a^{-2}\re(\rho dw_0)-\eps\re(\rho d)$, the remaining terms being
bounded. The coefficients for $w_0$ and $\overline w_0$ differ.
Choosing one of the two sets and the sign of $x$ gives $F>0$
at a finite point.

On $F=0$ we have $W=\eps f+(\gamma+i)J$. Put
\[
 T=f_x-if_y-\rho(U-d),\quad m=\re(T(U-d))-f,\quad
 C=\re((\gamma+i)T(U-d)).
\]
Since $\dot F=\re(-\rho W^2-\rho\lambda^2\delta-\eps T\dot U)$,
completing a square gives
\[
 \dot F=D\left(J+\frac{\eps C}{2D}\right)^2+\kappa\delta+\eps E,
 \qquad
 E=-\re(T\lambda U)+\eps\left(mf-\frac{C^2}{4D}\right).
\]
The coefficient of $x$ in $T$ is $\rho$, so $m$ is independent of
$x$ and $C$ is at most linear in $x$. With $Q_0=20-23y+16y^2$,
the exact check in \texttt{este/keskitys.py} gives
\[
 Q_0^4 E=A_0(y)x^2+B_0(y)xy+C_0(y)y^2 .
\]
It tests the indicated divisibilities by $y$ and $y^2$.
At $\eps=0,1/2$ the two polynomials $A_0,4A_0C_0-B_0^2$
have respective degree pairs $(8,16),(10,20)$, positive constant
terms and no real roots by rational root counting.
Hence $E\ge0$ throughout by affinity in $\eps$. Both quadratics
in $V$ are positive and $\kappa=105353876979/249825883230125$.
Thus $\dot F>0$, including at $x=y=0$.
On $M\cap\{F\ge0\}$ the relation $W=\eps U^2+O_M(|U|)$ yields
$(1+V)y^2=O_M(|U|)$ and $P=\eps|U|^2+O_M(|U|)$. Consequently
\[
 \tfrac12\frac d{dt'}|U-d|^2
 =\re(\lambda d\overline{(U-d)})+(\re\lambda-P)|U-d|^2<0
\]
on a sufficiently large circle, with $t'$ the rescaled time.

\paragraph{The range $0\le a\le1.26$, $h\ge h_*(a)$.}
Use $U=d\ell=x+iy$, $W=\lambda(z+a)=P+iJ$ and multiply the
field by $\lambda$. This gives
\[
 \dot U=d^3+a\lambda U-UW,\qquad \dot W=U\dot U-W^2-\lambda^2 h.
\]
Set $F=\re(\rho W)-f$ with
\[
 f=x^2-2\gamma xy+V(y)y^2+q_0x+r_0y+A_*,
 \qquad V(y)=\frac{k_0+k_1y+k_2y^2}{1+d_1y+d_2y^2}.
\]
Each of the 19 rows of \texttt{TABLE} in \texttt{este/peitto.py}
specifies $L,R,h_*(L),h_*(R)$ in units of $1/4000$ followed by
a common denominator and ten numerators giving the constants
\[
 t,\gamma,k_0,k_1,k_2,d_1,d_2,q_0,r_0,A_*
\]
on $[L,R]$, in that order. With
\[
 T=f_x-if_y-\rho U,\qquad m=\re(TU)-f,\qquad
 C=\re((\gamma+i)TU)
\]
we obtain on $F=0$
\[
 \dot F=D(J+C/(2D))^2+E,\qquad
 E=\kappa h+mf-\re(T(a\lambda U+d^3))-C^2/(4D).
\]
Write $Q_0=1+d_1y+d_2y^2$. The same script checks
$Q_0>0,\ k_2>0,\ \kappa>0,\ \im(\rho d)\ne0$ and expands
$Q_0^4 E=A_0(y)x^2+B_0(y)x+C_0(y)$.
At the 38 endpoints, counted with repetition and with $h=h_*(a)$,
the degree-$10$ and degree-$22$ polynomials $A_0,4A_0C_0-B_0^2$
are positive on $\R$. The script \texttt{este/taulukko.py} counts
real roots. Independently, \texttt{este/peitto.py} converts each
degree-$n$ polynomial $p$ to
$(1-s)^np(\pm s/(1-s))$ on $[0,1]$ and tests positivity of the
Bernstein coefficients after dyadic subdivisions. The closed
intervals cover $[0,1.26]$ and none straddles a knot. Affinity in
$(a,h)$ and $\kappa>0$ now imply $E>0$.

On the chosen leaf $W=U^2+dw_0 U-a\lambda+O(1/U)$. Taking $U=x$
gives $F=(\re(\rho dw_0)-q_0)x+O(1)$ and again one of the conjugate
choices yields an interior point. Since $V$ has positive limit at
infinity, $F\ge0$ on $M$ implies $y^2=O_M(|U|)$ and
$P=|U|^2+O_M(|U|)$, even if $V$ changes sign. Thus on a large circle
\[
 \tfrac12\frac d{dt'}|U|^2
 =\re(d^3\overline U)+(a\re\lambda-P)|U|^2<0.
\]
In each construction choose the circle after the interior point.
The cut-off set in $M$ is compact and regular, so Lemma~\ref{lem:sector}
gives the contradiction.

\paragraph{Openness in the barrier regions.}
Write $-a+i\sqrt h=\sqrt H e^{i(\pi-\eta)}$, $0<\eta\le\pi/2$.
Lemma~\ref{lem:eigen} gives the sufficient condition
\begin{equation}\label{neg:eigen}
 (1+2\sin\eta)\cos(\pi/4-\eta/2)
 -H^{-3/2}\cos(\pi/4+5\eta/2)>0 .
\end{equation}
For $a\ge1$ the first term exceeds $1/\sqrt2$ and the subtracted
quantity is at most $1/\sqrt2$, since $H^{-3/2}\le1$ and
$\pi/4+5\eta/2\in(\pi/4,3\pi/2]$. For $a<1$ in the second region,
$h\ge7/40>a^2/9$, so $\eta>\pi/10$ since $\tan^2(\pi/10)<1/9$.
Then the subtracted quantity is nonpositive. Both finite points are
therefore in the Poincar\'e domain. Lemma~\ref{lem:limit} yields
stability. We will also use \eqref{neg:eigen} whenever
$a/\sqrt H\le0.92$, since $0.92<\cos(\pi/10)$.

\subsection{The common real ray}\label{neg:ray}
Since $1.26^3>2$, it remains to consider $0\le a\le1.26$ and
$0<h\le h_*(a)$. With $M_0=h+a^2/9$ the real-ray polynomial of
Lemma~\ref{lem:ray} satisfies
\[
 1-2aM_0-3M_0r^2+2r^3+\tfrac43ar^4+\tfrac29r^6
 \ge1-2aM_0-M_0^3,
\]
by $a\ge0$ and $(r-M_0)^2(2r+M_0)\ge0$. To see strict positivity,
use the upper corner in each of the following rectangles with
$0\le h\le h_{\max}$.
\[
 \begin{array}{c|ccccc}
 a &[0,.25]&[.25,.5]&[.5,.9]&[.9,1.1]&[1.1,1.26]\\ \hline
 h_{\max}&.8&.45&.3&.225&.125\\
 \text{strict lower bound}&.07&.41&.23&.16&.21
 \end{array}
\]
Here $h_*(1.1)=.125$. Both $A$ and $Q$ are positive on the ray,
and its lift tends to $q$ whenever the entrance condition holds.
The same estimates apply for $h=0$ in this table.

In all remaining cases we argue directly with the Hausdorff limit
$K$ of Lemma~\ref{lem:limit}. Choose $(0,z_0)\in K$ on the test
line. By Lemma~\ref{lem:test}, $z_0$ is nonreal. The real ray gives
$\re(z_0-2B/3)\le0$. It suffices to find one admissible complex
path starting in an upper left direction and its conjugate, both
lifted from this same $z_0$. The three weak inequalities of
Lemma~\ref{lem:disk} then force $z_0=2B/3$.

\subsection{Small parameters and the period of a primitive}\label{neg:flow}
\begin{lemma}\label{neg:flowthm}
The model is stable for $0<H\le(177/500)^2$, $B\le0$, $h\ge0$.
This includes the double root $B=-2a$, $H=a^2$, $0<a\le177/500$.
\end{lemma}

\begin{proof}
Set $k=\sqrt H$, $b=a/k\in[0,1]$ and $L=2bk$. Here $L$ is a
coefficient. The real-ray proof applies throughout, since
$M_0\le H$ and $1-2aH-H^3>0$. We describe an autonomous flow
whose time primitive controls the winding of the complex path.
Let $\omega=e^{2\pi i/3}$ and
\[
 J=A^2+d\ell^5,\qquad \frac{d\ell}{dt}=\ell m,\quad
 m=Q/J,\qquad
 F'(\ell)=\frac{J}{\ell Q},\quad F(\ell)=9\log\ell+g(\ell),
 \quad g(0)=0 .
\]
Choose the argument in $(0,\pi)$. Inverting $\ell e^{g(\ell)/9}$
near zero gives $\ell=\omega e^{t/9}+O(e^{2t/9})$ with
$F=t+6\pi i$. The real parameter $d$ will be chosen below.
For $r=|\ell|$ set
\[
 y=\frac{r^3}{5+r^3},\quad \alpha=3-y,\quad
 \Delta=d\ell^5/A^2,\quad C=\sqrt{1+\Delta},\qquad \chi=\alpha/(AC).
\]
We will have $A\ne0$, $\re(1+\Delta)>0$ on the path, so the principal
root gives $\chi=1+(B/3)\ell+O(\ell^2)$. In the time of the disk
equation, $d\tau=dt/\alpha^2$, the coefficients are
\[
 A\chi=\alpha/C,\qquad
 \mathcal K=\alpha^2 R+3\alpha y(1-y)\re m,\qquad
 R=\frac{2+L\ell}{J}+\frac{Q\ell J'}{2J^2}.
\]
Indeed $(m/Q)/\chi^2=1/\alpha^2$ and $d\alpha/dt=-3y(1-y)\re m$.
For Lemma~\ref{lem:disk} take $s=e^{t/9}$. Then $D=9\,d/dt$,
so in this parametrization $D\ell/\ell=9Q/J$ and
$d\tau/d\log s=9/\alpha^2\to1$ as $s\to0$.
The tests below use $T=2-\mathcal K$, $S=3-A\chi$.

\smallskip\noindent\textit{The exit and return regions.}
Use these three closed boxes, omitting $k=0$ in the application.
\[
\begin{array}{c|cc|cccc}
 & k & b & |d| & R_1 & R_+ & R_-\\ \hline
 I &[0,1/4]&[0,1]&3/20&16/5&7/3&7/3\\
 II &[1/4,.354]&[0,1/2]&1/4&13/5&9/4&43/20\\
 III &[1/4,.354]&[1/2,1]&3/10&13/5&12/5&2
\end{array}
\]
In each case $R_1<1/k$. For $r\le R_1$ put
\[
 \begin{gathered}
 p=\tan(\arg\ell-2\pi/3),\qquad e=\ell/r=\omega(1+ip)/\sqrt{1+p^2},\\
 v=\frac{r^3}{1+r^3},\qquad j=bk,\quad u=rk^2,\quad n=b^2u .
 \end{gathered}
\]
The inner sector is $p_-\le p\le p_+$, where
\[
\begin{array}{c|ll}
 &100p_-/r&100p_+/r\\ \hline
 I &(50-33v)j-23u+33n-5/(1+r)&(62-34v)j-17u+29n+5/(1+r)\\
 II,III &(50-28v)j-20u+33n-6/(1+r)&(65-34v)j-17u+35n+6/(1+r)
\end{array}
\]
The boundaries are strictly ordered for $r>0$ since $0\le n\le u$.
The expansion $9m=1+L\ell/3+O(\ell^2)$ gives $p'(0)=bk/\sqrt3$
strictly between their initial slopes.

The following are exact tests, with both signs of $d$, in
\texttt{kulma/fast.cs} for I and \texttt{kulma/wide.cs} for II and III.
Their indices refer to the modes in the code.
\begin{enumerate}
\item[(0)] On the whole inner sector,
$\im e>0,\ \re(Q\overline J)>0,\ A\ne0,\ \re(1+\Delta)>0$
and, for $0<r\le R_1$, $\re T>|T-2S|$. At $r=0$ the latter test
is applied only after cancellation of the vanishing factor.
Interpolate linearly between $p_-$ and $p_+$ by an independent variable.
\item[(1,2)] On the lower and upper edges, respectively,
$dp/dr>p_-'$ and $dp/dr<p_+'$, using
\[
 \frac{dp}{dr}=(1+p^2)\frac{\im(Q\overline J)}{r\re(Q\overline J)} .
\]
At $r=0$ cancel the radial factor by the identity
\[
 \im(Q\overline J)/r=
 \im\big((Le+k^2r e^2)\overline J-(A+3)(Le+r^2e^3)-dr^4e^5\big).
\]
\item[(3)] For $e$ fixed in the \emph{exit} sector at $R_1$, test
$\re[(J(re)-9Q(re))/(rQ(re))]>f_i(r)$ on $0<r\le R_1$,
where
\[
 \begin{aligned}
 f_I&=3r^2+.93r^5-1/4,\\
 f_{II}&=21r^2/5+6r^5/5-1/4,\\
 f_{III}&=r^2+7r^5/5-1+c(r).
 \end{aligned}
\]
Here $c$ is $0,16,-25$ on the successive intervals cut at $2,5/2$.
The checks include both endpoints on each interval.
\item[(4,5)] On the right and left closed upper quadrants with
$r\ge R_+$ and $r\ge R_-$ respectively, $A\ne0$,
$\re(1+\Delta)>0$ and $\re T>|T-2S|$. These tests include limiting
expressions at $Q=0$. Parametrize $e$ by
$(\pm(1-s^2)+2is)/(1+s^2)$, $0\le s\le1$.
\end{enumerate}

Here are regular formulas for the two radial ends of these tests.
Near zero put
\[
 P_0=-1+Lk^2-2L^3/9+(3k^2-2L^2/3)\ell^2
       -2(1+L\ell/3)\ell^3-2\ell^6/9.
\]
Clearing denominators gives
\[
 \begin{aligned}
 \frac{R-2/9}{y}&=\frac{5+r^3}{J^2}
 \left[Ae^3P_0+dr^2e^5\left(2+L\ell+\tfrac52Q-\tfrac29(A^2+J)\right)\right],\\
 \frac Ty&=\tfrac29(3+\alpha)-\alpha^2\frac{R-2/9}{y}
               -3\alpha(1-y)\re m,\qquad
 \frac Sy=1+\frac{\alpha(5+r^3)dr^2e^5}{A^2 C(C+1)} .
 \end{aligned}
\]
Use the last two expressions in the disk test. At infinity take
$x=1/r$, $A_x=x^3A,\ J_x=x^6J,\ Q_x=x^2Q$. Thus
\[
 m=x^4Q_x/J_x,\quad
 R=\frac{x^4}{J_x}\left[
 x(2x+Le)+\frac{Q_x}{J_x}\left(A_x(Lx^2e+3e^3)+\tfrac52dxe^5\right)
 \right].
\]
The checks use four variables at scale $2^{38}$.
The two programs visit respectively $385\,104$ and $515\,824$
nodes, including the remaining tests below.

Since $dr/dt=r\re m>0$ in the sector, tests 0--2 force exit at
$r=R_1$ in finite forward time from every positive starting radius.
The original branch of $g$ is holomorphic for $|\ell|<1/k$.
Integrating test 3 along the straight radius to the exit point gives
\begin{equation}\label{neg:exit}
 \re F>9\log R_1+E_i,\qquad
 (E_I,E_{II},E_{III})=(198,85.7,80.8).
\end{equation}
We will show that the path thereafter stays in the exterior region
\[
 \{\im\ell>0\}\cap
 \big(\{r>R_+\}\cup\{\re\ell<0,\ r>R_-\}\big).
\]

\smallskip\noindent\textit{Bounding the original branch on the return boundary.}
The boundary in the upper half-plane consists of the two circular arcs
and the joining imaginary segment. On it we claim
\begin{equation}\label{neg:return}
 |g|<G_i,\qquad (G_I,G_{II},G_{III})=(190,83,77).
\end{equation}
For II and III, modes 6 and 7 of \texttt{wide.cs} bound
$|(J(re)-9Q(re))/(rQ(re))|$ by a piecewise linear majorant up to
$R_+$ on the closed right quadrant and $R_-$ on the closed left
quadrant, respectively. The 17 equidistant nodal values are
\[
\begin{array}{c|l}
 II,+ & 2,2,2,3,4,5,7,9,11,15,20,27,38,54,80,122,194\\
 II,- & 2,2,2,3,4,5,7,10,14,19,26,36,51,72,103,149,221\\
 III,+ & 3,3,4,4,5,6,8,10,13,16,20,26,34,44,59,78,103\\
 III,- & 3,3,3,4,5,6,7,9,12,16,22,29,41,57,86,152,313 .
\end{array}
\]
The integrals are $69.890625$, $82.5734375$, $57.45$, $76.25$ in
that order. The right-hand tests include the entire joining segment.

For I write $t_0=-b=\cos\theta$ with $\pi/2\le\theta\le\pi$.
Let $T_n,U_n$ be the Chebyshev polynomials of the first and second
kinds evaluated at $t_0$. With $X=k\ell$,
\[
 1/Q=\sum_{n\ge0} U_n X^n,\qquad
 J=(9-12t_0X+4t_0^2X^2)+(6-4t_0X)\ell^3+d\ell^5+\ell^6 .
\]
In the first parenthesis divided by $Q$, the coefficients for
$n\ge3$ are $8T_n+U_{n-4}$ with $U_{-1}=0$. In the second divided by
$Q$ they are $2U_n+4T_n$ for $n\ge0$. This follows from
$2t_0 U_{n-1}=U_n+U_{n-2}$ for $n\ge1$. Thus, using $|U_n|\le n+1$,
we can bound the first sequence for $n\ge1$ by $a_1=6,\ a_2=9$,
$a_n=n+5$ for $n\ge3$. At $R_0=7/3$, set $z_*=7/12$ and $D_*=3/20$.
Termwise integration of $(J/Q-9)/\ell$ bounds $|g|$ by
\[
 \begin{aligned}
 &\sum_{n=1}^{16}\frac1n
 \left[a_n z_*^n+2n R_0^3 z_*^{n-3}
 +D_*(n-4)R_0^5 z_*^{n-5}+(n-5)R_0^6 z_*^{n-6}\right]\\
 &\quad +\frac{2z_*^{17}+2R_0^3 z_*^{14}
       +D_*R_0^5 z_*^{12}+R_0^6 z_*^{11}}{1-z_*}<190 ,
 \end{aligned}
\]
omitting negative powers in the sum. The second line bounds the
geometric tail using $a_n/n\le2$. The displayed majorant is below
$189.17$, leaving a gap of more than $8$ from the lower bound $198$.
The rational comparison and
identities are checked in \texttt{kulma/tarkista.py}. The estimates
hold also at $t_0=-1$ by the endpoint values of the polynomials.

\smallskip\noindent\textit{The period.}
Suppose first $b<1$. The upper root $u_*=e^{i\theta}/k$ of $Q$
has modulus $1/k>R_1$ and lies in the exterior region. Tests 4--5
therefore give $A(u_*)\ne0$, $\re(1+\Delta(u_*))>0$ and
$J(u_*)\ne0$. In particular $\chi$ is bounded near $u_*$.
In the open upper half-plane $F'$ has just this one pole.
Continuations of the primitive to the same point differ by integer
multiples of $2\pi i\gamma$ with $\gamma=\operatorname{Res}_{u_*}F'$.
Since $u_* Q'(u_*)=2i e^{i\theta}\sin\theta$, substitution gives
\begin{equation}\label{neg:period}
 2\pi\re\gamma=\frac{\pi}{k^6}
 \left[U_4+dkU_3-16k^3 b(1-b^2)+k^6(4b^2-9)\right].
\end{equation}
Choose the sign of $d$ maximizing the absolute value of the bracket.
All preceding checks hold for both signs.

For I, if $|U_3|\ge1/2$, the maximum is at least $D_* k/2$.
Otherwise $|U_4|>1/2$ by $1=U_4\cos4\theta-U_3\cos5\theta$.
The maximum is then at least $1/2-16k^3-9k^6>D_* k/2$.
Consequently $|2\pi\re\gamma|\ge76.8\pi>190+6\pi$.
For II and III mode 8 of \texttt{wide.cs} checks that the larger
absolute bracket in \eqref{neg:period} exceeds $36k^6$, using
$U_4=16b^4-12b^2+1$ and $U_3=4b-8b^3$. Thus
$|2\pi\re\gamma|>36\pi>83+6\pi$ there.

If $b=1$ the double zero $u_*=-1/k$ lies on the real axis.
The primitive is single-valued in the upper half-plane and we take
$d>0$. No estimate on a simple-pole residue is used. Tests 0--5 in I
and 0--7 in III include the closed side $b=1$.

\smallskip\noindent\textit{Exclusion of a return and the two possible endpoints.}
After exit the flow cannot meet the real axis or an equilibrium at
finite time by local uniqueness, since $J\ne0$ throughout the closed
exterior region. On a first return to its upper boundary,
\eqref{neg:return} puts the imaginary part of the original branch
in $(-G_i,9\pi+G_i)$. This differs from $6\pi$ by less than
$G_i+6\pi$, so the period estimate forces the continued value to be
the original one. This is automatic for $b=1$. The real part would
be at most $9\log R_++G_i$, contradicting \eqref{neg:exit} since
$\re F$ increases at unit speed. The speed $|\ell Q/J|$ is bounded
in the exterior region and is $O(r^{-3})$ at infinity. The path thus
continues for all later times.

There is either an unbounded subsequence or a subsequence tending
to $u_*$. Indeed, near any other finite limit point, even on the real
axis, $F'$ admits a bounded local primitive on a sufficiently small
disk. Its intersection with the upper half-plane is connected. Match
the additive constant on one visit. On later visits only bounded
integer multiples of the period can occur, since the continued
imaginary part is fixed and the period has nonzero imaginary part.
In the double-root case there is no period. Boundedness of the real
parts would contradict $\re F=t$.

The unbounded subsequence gives $q$ as a limit of the lift since
$\chi=O(r^{-3})$. At $u_*$, boundedness of $\chi$ gives $Z=Q\chi V\to0$
and $z\to1/u_*$. For $b\le.9$ the resulting finite singularity is
excluded by \eqref{neg:eigen} and Lemma~\ref{lem:limit}. For
$.9\le b<1$, the bracket in \eqref{neg:period} is at least
\[
 1.7776-16(.354)^3-9(.354)^6-4(.3)(.354)>0 .
\]
Thus $\re(1/\gamma)>0$. The derivative of the path field at $u_*$
is $1/\gamma$, so $|\ell-u_*|^2$ increases strictly in a punctured
neighborhood, precluding even a subsequential approach. For $b=1$
the finite singularity has eigenvalues $0,a-a^{-2}$ with $0<a<1$.
It is an excluded saddle-node.

These endpoint contradictions apply to a lift entering the disk.
For direction $\overline\omega$ conjugate the path and its auxiliary
functions, keeping the very same initial point $(0,z_0)\in K$.
The lower pole has the conjugate local behavior. Neither argument
assumes that $K$ is conjugation invariant. Section~\ref{neg:ray}
now gives the contradiction in all three boxes.
\end{proof}

\subsection{The narrow strip near zero}\label{neg:strip}
For $b=a/\sqrt H$ consider the boxes
\[
\begin{array}{c|ccc}
 H&(0,2/5]&[2/5,17/25]&[17/25,4/5]\\ \hline
 0\le b\le&3/10&1/5&3/20\\
 \text{rows}&0\text{--}2&3\text{--}4&5\text{--}6
\end{array}
\]
In each box use Section~\ref{pos:steering} with
$t=-b$, $l=-2b/3$, $y=s\sqrt H$, $\nu=H^{3/2}$. The first
four entries of each row in \texttt{polku/v1.cs} are the bounds
on $b,H$ followed by the ten coefficients in the order given before
\eqref{pos:path}, all in units of $10^{-4}$. The sign change
enters the denominator of the rational path as well as $E,Q$ and
$m$. The symbolic cancellation modulo $y^4$ holds for either
sign of $l$ and is tested by the same polynomial identity.
The initial direction remains $\omega$. At $y=1$ the first chart
checks $\im(\eta\overline E)>0$, and the second checks
$\re\rho_*<0$ or $\im\rho_*>0$ throughout, selecting the matching
square root.

For rows 0--2 use $\nu\le.253$, since $(2/5)^3<.253^2$.
In the near chart the variable $k=y^3/(y^3+\nu)$ satisfies
$y^3(1-k)\le.253k$. Use $z_*=y^3/k$ when the lower bound on $k$
is positive, and $z_*\in y^3+[0,.253]$ otherwise. Use $\nu$ directly
in the far chart. Rows 3--6 use $H$ in both charts. The two charts for
each row pass the disk, denominator and branch tests at scale $2^{37}$
with $312\,672$ nodes, $156\,021$ verified leaves and $322$ leaves
excluded by a necessary condition. Thus both conjugate paths give
the required inequalities. For $a\le.1062$ and $.125316\le H\le.8$
the bounds on $b$ follow by dividing $.1062$ by the square root
of the lower endpoint in each applicable band. For $a\le.1062$
and $H\ge.8$ the barrier applies since $.8-a^2\ge .8-1.4a=h_*(a)$.

\subsection{Arcs turning towards the negative real axis}\label{neg:arc}
We now use the 39 rows of \texttt{kaari/kaaret.csv}. In units
of $10^{-5}$ each specifies
\[
 a_{\min},a_{\max},h_{\min},h_{\max},
 t,\delta,C,E,F,d,J,n_4,n_5,n_6,n_7,U,V_0.
\]
Use Lemma~\ref{lem:start}, in particular $\lambda=B/3$ and
\eqref{eq:jet}. Prescribe the cubic coefficient
\[
 p_3=-\frac{\lambda(36\lambda^2-12H)t^2+
 \lambda(H-\lambda^2/2)+2(3t^2-1)/3}{3v_0}+\delta .
\]
Let $P=1+Er+Fr^2+dr^3+Jr^4$. Form $M$ by truncating
$P(t+p_1r+p_2r^2+p_3r^3)$ through degree three and adding
$\sum_{j=4}^7 n_jr^j$. Set
\[
 p=M/P,\quad e=\frac{-p+i}{\sqrt{1+p^2}},\quad \ell=re,\quad
 D=r\,d/dr,\qquad m=1+\frac{iDp}{1+p^2}.
\]
Here $J,n_7,t,C,V_0>0$. Hence $p\sim(n_7/J)r^3$, so the limiting
direction is $-1$. The upper half-plane contains the whole finite
path for $r>0$. Define
\[
 y=\frac{Cr^3}{1+Cr^3},\quad z_*=\frac{V_0r^3}{1+V_0r^3},\quad
 b_*=U z_*(1-z_*),\quad \alpha=3-y-b_* .
\]
Thus $-D\alpha=3y(1-y)+3b_*(1-2z_*)$. The control $U$ can have
either sign. Use \eqref{eq:phase} and \eqref{eq:control} with
$W=A^2m\overline Q$.

The tasks for \texttt{kaari/check.cs} are positivity of
$P,\alpha,\re W$ and the strict disk inequality \eqref{eq:margin}.
For $0\le r\le1/2$ use $T/y,S/y$, with
\[
 \begin{aligned}
 P\frac{p-t-p_1r-p_2r^2}{r^3}
 &=p_3+(n_4-tJ-p_1d-p_2F)r+(n_5-p_1J-p_2d)r^2\\
 &\quad +(n_6-p_2J)r^3+n_7r^4,\\
 b_*/y&=UV_0(1/C+r^3)(1-z_*)^2 .
 \end{aligned}
\]
For $1/2\le r\le1$ use the original expressions. For
$0\le x=1/r\le1$ put $P_x=x^7P(1/x)$, $M_x=x^7M(1/x)$ and
test $P_x/x^3>0$ up to $x=0$. Now
\[
 e=\frac{-M_x+iP_x}{\sqrt{M_x^2+P_x^2}},\qquad
 m=1+ix\frac{M_xP_x'-P_xM_x'}{M_x^2+P_x^2},
\]
where the primes are $x$-derivatives. A common dyadic multiplier
on both polynomials and their derivatives cancels. In general set
\[
 A_x=x^3A,\quad V_x=-Bx^2 e+3e^3,\quad x^2 Q=\gamma Q_0,
 \qquad W_x=A_x^2m\overline{Q_0}
\]
with $\gamma>0$ on the actual path. Then $W_x=x^8 W/\gamma$
has the same phase and phase derivative. In \eqref{eq:control} use
\[
 R_0=x^4\frac{x(2x-Be)+\gamma Q_0 V_x/A_x}{A_x^2},\qquad
 g=x^4\gamma\frac{|Q_0|}{|m|\,|A_x|^2},\qquad D=-x\,d/dx.
\]
Here $\gamma=1$. The 117 chart tests at scale $2^{40}$ visit
$12\,085\,554$ nodes. The bounded amplitude gives
$\chi=O(r^{-3})$, so the forbidden endpoint of each lift is $q$.
In particular these tests use no local assertion at the finite
singularities. They apply also on $h=0$ within the rows by
Lemma~\ref{lem:test}. The lower bound on the real-ray polynomial
exceeds $.22$ at the upper corners of all 39 rectangles.

\subsection{Spirals ending at a finite singularity}\label{neg:pole}
The last paths have an initial polynomial part and an infinite
logarithmic spiral. They use 21 rows in \texttt{napa/nap.cs},
nine in \texttt{napa/lisaa.json} and one in \texttt{napa/kiila.json}.
Each row lists, in units of $10^{-4}$,
\[
 a_{\min},a_{\max},h_{\min},h_{\max},
 c,t,\gamma,j,C,F,\alpha_\infty .
\]
Here $0<c<1$, $t,C>0$ and $h_{\min}>0$. Again $k=\sqrt H$ and
$b=a/k$. At the lower right corners $b<.92$, and at the upper
right corners $1-2aM_0-M_0^3>.34$. Monotonicity, \eqref{neg:eigen}
and Lemma~\ref{lem:limit} exclude both affine singularities from
$K$ and the real ray applies.

Use the coordinates and factorization
\[
 \zeta=k\ell,\quad \zeta_*=-b+i\sqrt h/k,\quad
 Q=(1-\zeta/\zeta_*)(1-\zeta_*\zeta),\quad
 A=3+2b\zeta+k^{-3}\zeta^3 .
\]
On each piece take $m=D\zeta/\zeta$, $N=m/Q$, $W=A^2N$ in
\eqref{eq:phase}, with $S=3-\alpha\sqrt{\rho}$. Set
$J=(2b\zeta+3k^{-3}\zeta^3)/A$ in
$R_0=(2+2b\zeta+QJ)/A^2$ and $g=1/(|A|^2|N|)$ in
\eqref{eq:control}.

\paragraph{Initial segment.}
For $0<s\le1$ let $y=cs$, $r=y/k$, $D=r\,d/dr$ and take
\[
 \begin{aligned}
 p&=t+\tfrac23 b v_0 y+t(16b^2/9-1)y^2+\gamma y^3+j y^4,
 &\zeta&=y(-p+i)/\sqrt{1+p^2},\\
 Y&=Cr^3/(1+Cr^3),\quad P=r^6/(4+r^6),
 &\alpha&=3-Y-FP(1-P).
 \end{aligned}
\]
Here $P=z_6$ in the notation of Section~\ref{sec:disk}. Then $|\zeta|\le c<1$ and \eqref{eq:jet} holds with the next
coefficients $p_3=\gamma k^3$ and $p_4=j k^4$.
Use $-D\alpha=3Y(1-Y)+6FP(1-P)(1-2P)$ and the phase of
$A^2m\overline Q$ as in Lemma~\ref{lem:start}.

\paragraph{Spiral.}
Denote the end data by $\zeta_0,m_0,\alpha_0$. Set
\[
 d=\zeta_*-\zeta_0,\qquad \kappa_0=m_0\zeta_0/d,\qquad
 \kappa=1+i\frac{\im\kappa_0}{\re\kappa_0}.
\]
The join test is $\re(m_0\zeta_0\overline d)>0$. With $D=d/dx$,
take
\[
 \zeta=\zeta_*-d e^{-\kappa x},\qquad
 \alpha=\alpha_\infty+(\alpha_0-\alpha_\infty)e^{-x},
 \qquad 0\le x<\infty .
\]
The new tangent at zero is $\kappa d=m_0\zeta_0/\re\kappa_0$,
a positive multiple of the old one. Thus $\rho,\chi,V$ are
continuous at the join. For finite $x$ we have $\zeta\ne\zeta_*$.
Cancellation of $\zeta_*-\zeta$ gives
\[
 \begin{aligned}
 D\zeta&=\kappa(\zeta_*-\zeta),&
 N&=\frac{\kappa\zeta_*}{\zeta(1-\zeta_*\zeta)},\\
 D\phi&=\im\left(2mJ-m+\frac{\zeta_*D\zeta}{1-\zeta_*\zeta}\right).
 \end{aligned}
\]
All denominators in these reduced expressions are tested, including
at the limiting point, along with $\alpha>0$, $\re W>0$ and
\eqref{eq:margin}. Thus the path avoids zero and the other root.
By Lemma~\ref{lem:disk} an interior lift continues for all finite
$x$. Since $A$ stays away from zero, $\chi$ is bounded, whence
$Z=Q\chi V\to0$. The lift approaches the excluded singularity
$(\zeta_*/k,k/\zeta_*)$. This uses only continuation along the
spiral, even if the lift changes sheets between turns.

\paragraph{Enclosing the exponential.}
For each row the four tests use $0\le s\le1/2$ with $T/Y,S/Y$
extended to zero, $1/2\le s\le1$ with $T,S$, $0\le x\le12$ and
$x\ge12$. At scale $L=2^{40}$ the three tables give respectively
$84,36,4$ successful tests and $1\,220\,436$, $202\,376$, $11\,800$
nodes. The following bounds supplement the arithmetic in
Section~\ref{sec:cert}.

For either complex exponential write the argument as $z$ with
center $z_c$ and component radii $R_u,R_v$. Put
\[
 n=\max(0,\min(15,\lfloor-\re z_c-R_u\rfloor)),\qquad
 E=(3/8)^n .
\]
On the segment from $z_c$ to $z$ the exponential has modulus at
most $E$, since $\exp(1)>8/3$. For $n=0$, a rounded time interval
can extend one mesh unit to the left of zero. The center and each
actual time remain nonnegative, so both exponent arguments and
the entire joining segment lie in the closed left half-plane.
For $n>0$ the full enclosure has real upper endpoint at most $-n$.
The code checks $\re z_c\le0$ and rounds $E$ upwards at every
multiplication by $3/8$. One can use $[-E,E]$ on both components.

For a sharper enclosure divide $z_c$ by a power of two until its
modulus is at most $1/8$, enclosing both division errors. Use the
Taylor polynomial of degree nine with component errors bounded by
$\exp(1/8)8^{-10}/10!<1/L$, then square back. The affine
approximation $\exp(z_c)(1+z-z_c)$ has integral remainder at most
$E(R_u^2+R_v^2)/2$ in modulus. All error bounds are rounded up.
For $x\ge12$ use $[-2^{-17},2^{-17}]$ directly on the components
of both exponentials, since $\sum_{j=0}^{15}12^j/j!>2^{17}$.

\begin{proof}[Conclusion of Proposition~\ref{neg:theorem}]
It remains to check the coverage for $.1062\le a\le1.26$,
$0<h\le h_*(a)$. The rational test \texttt{peitto.py} splits
the interval at the vertical sides of the 39 arc and 31 spiral
rectangles and the knots of $h_*$. The script also splits the
interval $[.21,.25]$ at $a=.212$. In each closed strip $[l,r]$
start at height $\max(0,.125316-r^2)$. When positive this much
is covered by Lemma~\ref{neg:flowthm}. Otherwise coverage must
begin at zero. Among rectangles spanning the entire strip, take
the lower edges in increasing order and extend the height to each
higher top whose bottom has been reached. The resulting height
must reach $h_*(l)$ since $h_*$ decreases.

The test succeeds on all 26 strips. At the four left endpoints
$.25$, $.90$, $.95$ and $1.00$, the height equals $h_*(l)$.
The corresponding heights are $.45$, $.225$, $.20$ and $.175$. For example, on $[.25,.30]$ the initial height
$.035316$ reaches the next bottom $.035$. All endpoints are included.
In each remaining rectangle the initial direction of the upper path
$(-t+i)/\sqrt{1+t^2}$ with $t>0$ and its conjugate therefore give
the two bounds of Section~\ref{neg:ray}. Together with the real
ray they force $z_0=2B/3$, contrary to Lemma~\ref{lem:test}.
\end{proof}

\section{Real roots for nonpositive \texorpdfstring{$B$}{B}}\label{real:main}

Write
\[
 B=-2a,\qquad H=a^2-k^2,\qquad a,k\ge0 .
\]
The two roots of $X^2-BX+H$ are $-a-k$ and $-a+k$.
The region $k\le a$ includes the collision at $k=0$ and the loss of
an affine singularity at $k=a$. For $k>a$ the positive real ray
will stop at a finite singularity.

\begin{proposition}\label{real:thm}
Every $N_{-2a,a^2-k^2}$ with $a,k\ge0$ is stable.
\end{proposition}

We first dispose of the unbounded part by a rational graph. On the
remaining bounded part we use an angular estimate near the origin
and explicit paths on the other parameter boxes.
Throughout, assume failure of stability and take the compact set $K$
of Lemma~\ref{lem:limit}.

\subsection{An energy identity and a separatrix}

Set $b=a+k$, $c=a-k$. In the affine chart of Lemma~\ref{lem:test}
we have $\dot\ell=1-\ell z$ and $\dot z=\ell\dot\ell-(z+a)^2+k^2$.
Where $\ell\ne0$, write $r=-1/\ell$ and $R=(1-\ell z)/\ell^2$.
Then $z=R/r-r$ and
\begin{equation}\label{real:energy}
 \dot r=R,\quad \dot R=f(r)R-g(r),\qquad
 f(r)=3r-2a-r^{-2},\quad g(r)=r(r-b)(r-c).
\end{equation}
The affine singularities are $(j,0)$ in these coordinates for the
nonzero values $j=b,c$. The trace there is $f(j)$ and the determinant
is $g'(j)$. In particular, if $c<0$, then $g'(c)=-2kc>0$ and $f(c)<0$.
This point is in the Poincar\'e domain and lies outside $K$.

\begin{lemma}\label{real:energytest}
On each of the lines $u=0$ and $v=0$, every point of $K$ is nonreal.
\end{lemma}
\begin{proof}
Lift a putative real point to the unit sphere, choosing the sign so
that $u,v\ge0$. For $N=N_{B,H}$ the real vector field
$N(P)-\langle N(P),P\rangle P$ preserves this quadrant in forward
time. Indeed, on $v=0$ its $v$-component is $u^2$, and on $u=0$
its $u$-component is $v^2$. The two lifts of $q$ are excluded.
The orbit projects into $K$ by saturation and cannot reach a zero
in finite time. Its nonempty compact forward limit set is invariant
in both time directions, hence lies in the open quadrant. There
$r<0$ and the only possible singularity, at $r=c<0$, has already
been excluded. Passing to \eqref{real:energy} changes time by a
positive factor $v$. In this time
\[
 \frac{d}{dt}\left(\tfrac12R^2+\int_0^r g(s)\,ds\right)=f(r)R^2,
 \qquad f(r)<0.
\]
At a minimum on the limit set the energy must stay constant along
the forward orbit. Thus $R=0$ throughout that orbit, forcing $g(r)=0$,
a contradiction.
\end{proof}

When $0<k<a$, the saddle at $c$ is also excluded from $K$.
For its positive eigenvalue $\lambda$ a separatrix $R=(r-c)W$ solves
\[
 (r-c)W'=f(r)-W-r(r-b)/W,\qquad W(c)=\lambda.
\]
The right side vanishes at $(c,\lambda)$ and its $W$-derivative there
is $-1+g'(c)/\lambda^2<0$. Indeed, after translation the equation
becomes $t w'=-\mu w+E(t,w)$ with $\mu>0$ and $E(0,0)=E_w(0,0)=0$.
On a small closed ball of functions holomorphic in a disk, continuous
up to its boundary and vanishing at zero, the map
\[
 w(t)\longmapsto\int_0^1 s^{\mu-1}E(st,w(st))\,ds
\]
is a contraction. First take the ball and disk small enough for
$|E_w|\le\mu/2$, then shrink the disk until $\sup|E(t,0)|$ is at most
$\mu/2$ times the ball radius. The fixed point solves the equation
by coefficient comparison and is real on the real axis by uniqueness.

Take the branch $r<c$, $R<0$. Since $g>0$ on $(0,c)$, the equation
$dR/dr=f-g/R$ continues it with $R<0$ as $r$ decreases to zero.
On compact subintervals the right side is positive near $R=0^-$
and bounded for large $|R|$. Since $z=R/r-r<0$, we obtain
$[\ell:1:z-\ell^2+2a]\to q$. Lemma~\ref{lem:limit} now applies
to this smooth separatrix.

\subsection{Graph estimates for large parameters}\label{real:large}

We prove stability on the three regions
\begin{equation}\label{real:regions}
\begin{array}{ll}
 \mathrm{I}  & a^3\ge200/133,\\
 \mathrm{II} & 1/2\le a\le1.146,\quad 6a+8k\ge7,\\
 \mathrm{III}& 0\le a\le1/2,\quad 18a+20k\ge19 .
\end{array}
\end{equation}
In these regions $K$ misses every singularity. For $k=0$ we have
$a>1$ and the finite point has trace $a-a^{-2}\ne0$ and determinant
zero. For $k>0$ we have $g'(b)=2kb>0$ and
$f(b)=b+2k-b^{-2}>0$. Indeed $b\ge1$ in I and II, using
$8b\ge7+2a$ in II, while in III we have $b\ge19/20$ and $k\ge1/2$.
The preceding subsection treats $c\ne0$, and $c=0$ gives no further
affine point.

Reverse time and set $X=-\ell=x+iy$, $Y=-z=U+iV$. Thus
\[
 \dot X=1-XY,\qquad \dot Y=-X\dot X-Y^2+2aY-H .
\]
For a differentiable function $L$ bounded below, put
\[
 G=U-L(x)-y^2,\qquad M=x^2+2a-L+xL',\qquad
 A_L=M-(L')^2/4,\qquad C_L=ML-H-x-L'.
\]
Direct substitution on $G=0$ gives
\begin{equation}\label{real:graph}
 \dot G=(V-yL'/2)^2+A_Ly^2+C_L .
\end{equation}
It suffices that this be positive at every point of $K$ on the
boundary. In fact, at a point $[1:0:w_0]\in K$, Lemma~\ref{real:energytest}
gives $\im w_0\ne0$. Along its leaf
$Y=-X^2+w_0X+2a+O(1/X)$, so on $X=iy$ one sign of $y$ gives $G>0$
for large $|y|$. Uniformly on the affine part of $K$ one has
$Y=-X^2+O_K(|X|)$ as $|X|\to\infty$, since otherwise $w/u$ would
be unbounded with $v/u\to0$, forcing $q\in K$. Consequently on
$G\ge0$ one has $x^2=O_K(|X|)$ and $U=|X|^2+O_K(|X|)$.
On a sufficiently large circle $|X|=T$ this gives
$\tfrac12(d/dt)|X|^2=x-U|X|^2<0$. The set
$K\cap\{G\ge0,\ |X|\le T\}$ is compact in this chart, since the only
possible missing point would be $q$. Lemma~\ref{lem:sector} gives
the contradiction.

\paragraph{Region I.}
Use
\[
 P(t)=t+\frac{t^2(6-5t+t^2)}{12-9t+8t^2},\qquad
 t=1-ax,\qquad L(x)=a+a^{-2}P(t).
\]
The denominator is positive and $P(t)\sim t^2/8$ at infinity.
With $\eta=a^{-3}$, $J=t-1+P'$ and $N_0=(t-1)J-P$, direct substitution
gives
\[
 A_L=a\bigl(1+\eta(N_0-(P')^2/4)\bigr),\qquad
 C_L=k^2+a^{-1}t^2 C_0,\quad
 C_0=\frac{tJ+\eta N_0P}{t^2}.
\]
The last quotient extends across zero by cancellation. Both the
parenthesis in $A_L$ and this quotient are strictly positive on the
real line. The exact test in \texttt{kaksois/este.py} multiplies each
by $(12-9t+8t^2)^4$ at $\eta=0,133/200$ and finds a positive value
at zero and no real root for each polynomial. Affine dependence on
$\eta$ gives the claim. Equality in \eqref{real:graph} could only
occur for $k=t=y=V=0$, giving the excluded singularity $(X,Y)=(1/a,a)$.

\paragraph{Regions II and III.}
Set $H_*(a)=a^2-\kappa(a)^2$ with $\kappa(a)=(7-6a)/8$ in II and
$\kappa(a)=(19-18a)/20$ in III. In each case $\kappa>0$, $H\le H_*$
and $H_*$ is convex. The lists in \texttt{kaksois/kuusi.py} and
\texttt{kaksois/erimerkkiset.py} partition the respective $a$-ranges
into 24 and 13 closed subintervals with shared endpoints. For each row
$(l,r,u,v,w,d,p)$ take, on $[l,r]/10^4$,
\[
 L=N/D,\qquad N=u+vx+wx^2,\qquad D=10^5+dx+px^2 .
\]
Here $p>0$ and $d^2<4\cdot10^5p$, so $D>0$ and $L$ is bounded.
Set $T=N'D-ND'$ and $M_0=(x^2+2a)D^2-ND+xT$. The two polynomials
\[
 4D^4 A_L=4M_0D^2-T^2,\qquad
 D^3 C_L=M_0N-(H+x)D^3-TD
\]
are positive for all real $x$ at both endpoints with $H=H_*(a)$.
This implies positivity throughout each interval by affine dependence
on $(a,H)$, since the chord lies above the graph and decreasing $H$
only increases $C_L$.

The last two tests certify positivity by exact real root counts and
also by subdivision. After clearing positive denominators, for a
polynomial $\sum_{i=0}^n c_i x^i$ substitute $x=\pm t/(1-t)$ and
multiply by $(1-t)^n$. On $[0,1]$ its Bernstein coefficients scaled
by $n!$ are $(\pm1)^ic_i i!(n-i)!$. Bisect by de Casteljau subdivision
until every coefficient is positive. The respective totals are
96 and 52 root counts, and 438 and 200 accepted subintervals.

\subsection{The ray and the two upper half-plane constructions}
\label{real:ray}

The rest of the proof uses $a\le1.15$ when $k\le a$, and $a\le1/2$
when $k>a$. Let $(0,z_0)\in K$ and put $w=z_0-2B/3$.
On the positive real ray $A=3+2ar+r^3>0$ and
$Q=(1+(a+k)r)(1+(a-k)r)$. With $M=a^2/9-k^2$ the polynomial
in Lemma~\ref{lem:ray} is
\[
 F=1-2aM-3Mr^2+2r^3+\tfrac{4a}{3}r^4+\tfrac29 r^6.
\]
It is at least one if $M\le0$. Otherwise $2r^3-3Mr^2\ge-M^3$ gives
\[
 F\ge1-2aM-M^3\ge1-2(23/20)^3/9-(23/20)^6/729>0.
\]
If $k\le a$, the ray runs to infinity and a lift from $\re w>0$
would tend to $q$. If $k>a$, stop at the first zero $1/(k-a)$
of $Q$. The lift would satisfy $1-rz\to0$ and hence tend to
the excluded point $(c,0)$ in \eqref{real:energy},
that is, $(\ell,z)=(1/(k-a),k-a)$. We have proved $\re w\le0$.

It now suffices to construct a path to infinity starting in direction
$(-t+i)/\sqrt{1+t^2}$ with $t>0$, satisfying Lemma~\ref{lem:disk} and
$\chi=O(|\ell|^{-3})$ at infinity. Indeed, this path and its conjugate
lift from the same $z_0$. The inequalities
$-t\re w\pm\im w\le0$ would imply $w=0$, contradicting
Lemma~\ref{real:energytest}. We give first a path defined by a flow,
then paths defined by rational functions of the radius.

\subsection{An angular estimate near the origin}\label{real:small}

Assume $0<a\le1/4$ and $0<k\le a$. The case $k=0$, $0<a\le1/4$
is covered by the double root argument of
Section~\ref{neg:flow}, and the origin is covered by the
nonnegative quadrant. Here $\lambda_\pm=a\pm k$, $L=2a$ and
$Q=(1+\lambda_+\ell)(1+\lambda_-\ell)$. Use the flow of
Section~\ref{neg:flow} at $d=0$. In the formulas from that section
replace its $k^2$ by $H$ and put $L=2a$. In particular,
\[
 A=3+L\ell+\ell^3,\qquad \dot\ell=\ell m,\quad m=Q/A^2,\quad
 \ell\sim\omega e^{t/9}\ \ (t\to-\infty),\qquad \omega=e^{2\pi i/3}.
\]
For $\ell=re^{i\theta}$ put $y=r^3/(5+r^3)$, $\alpha=3-y$,
$\chi=\alpha/A$. The disk condition reduces to
\begin{equation}\label{real:disk}
 \begin{aligned}
 \mathcal K&=\frac{\alpha^2}{A^2}
       \left(2+L\ell+Q\,\frac{\ell A'}A\right)
              +3\alpha y(1-y)\re m,\\
 4y(2-\re\mathcal K-y)&>(\im\mathcal K)^2 .
 \end{aligned}
\end{equation}
We have $\dot r=r\re m$ and $\dot\theta=\im m$. We will keep the
phase of $m$ between $-\pi/2$ and $\pi/2$ throughout the outer part of
the trajectory, where $Q$ can have zeros on the real boundary.

\paragraph{Inner sector.}
Take $R=9/4$, $p=\tan(\theta-2\pi/3)$ on the branch through $2\pi/3$,
and
\[
 0<r\le R,\qquad 0\le p\le \min(r,1)/4.
\]
Since $9m=1+L\ell/3+O(r^2)$, we have $p'(0)=a/\sqrt3\in(0,1/4)$.
The first four tests in \texttt{kulma/real.cs}, detailed below, give
\eqref{real:disk} and $\re(Q\overline{A^2})>0$ throughout this sector,
and on its upper edge
\[
 \frac{dp}{dr}=(1+p^2)\frac{\im(Q\overline{A^2})}
                               {r\re(Q\overline{A^2})}
 <\begin{cases}
    1/4&0<r\le1,\\
    0&1\le r\le R .
   \end{cases}
\]
Both tests hold at the corner. On $\ell=r\omega$ set
$D=3+r^3$, $v=Lr$, $w_1=Hr^2\le v^2/4$. Then
\[
 \frac2{\sqrt3}\im(Q\overline{A^2})
 = D^2(v-w_1)-2Dv(1-w_1)+v^2(1-v).
\]
For $v\le1$ the first two terms are at least $Dv(3D/4-2)>0$.
For $1<v\le9/8$ they are at least $Dv(23D/32-2)\ge15/32$, while
the last is at least $-81/512$. Thus the trajectory stays in the
sector and reaches $R$ in finite forward time, since the radial
speed has a positive lower bound away from $r=0$.

\paragraph{Outer sector.}
For $r\ge R$, $2\pi/3\le\theta<\pi$ take
\[
 \beta=\arg(1+\lambda_+\ell)+\arg(1+\lambda_-\ell),\quad
 \gamma=\arg A,\qquad \varphi=\beta-2\gamma .
\]
The arguments in $\beta$ lie in $[0,\theta)$ and $0<\beta<2\theta$.
Also $0<\gamma<\pi$, since $\im A=Lr\sin\theta+r^3\sin(3\theta)>0$.
At entry $\theta\le2\pi/3+\arctan(1/4)<3\pi/4$, and
$\re A\ge3-LR>0$ since $\cos(3\theta)>0$. Thus
$-\pi<\varphi<3\pi/2$ and $\re m>0$ imply
\begin{equation}\label{real:phase}
 -\pi/2<\varphi<\pi/2 .
\end{equation}

At $\theta=2\pi/3$, the preceding lower edge calculation still gives
$\im m>0$ for $v\le1$. If $v\ge1$, then
$\beta\ge\arg(1+v\omega)\ge\pi/3$. Indeed
$\im(Q\overline{(1+v\omega)})=w_1(v-1)\sqrt3/2\ge0$ and the
argument difference lies in $(-\pi,\pi)$. On that edge
$\gamma\le\arcsin(v/D)<\pi/6$. Thus $\varphi>0$ in this latter case,
so the angular velocity points inward as long as
\eqref{real:phase} holds, including a possible upper equality.

Set $c_\theta=-\cos\theta$, $e=e^{i\theta}$ and $D_A=\ell A'$.
The last test in \texttt{kulma/real.cs} gives \eqref{real:disk} on the
outer sector and the implication
\begin{equation}\label{real:phasecert}
 \left.
 \begin{array}{c}
 c_\theta\le15/16\quad\text{or}\\
 \re(A\overline e)+\im(A\overline e)\le0
 \end{array}\right\}
 \ \Longrightarrow\
 (2\re(D_A/A)-1)\sin\theta>1 .
\end{equation}
Under its hypothesis
\[
 \partial_\theta\varphi=
 \sum_{\pm}\re\frac{\lambda_\pm\ell}{1+\lambda_\pm\ell}
              -2\re\frac{D_A}A
 \le 1+\frac1{\sin\theta}-2\re\frac{D_A}A<0 .
\]
For the bound use $\re(xe/(1+xe))=1/2+(x^2-1)/(2|1+xe|^2)$ and
$|1+xe|^4-(x^2-1)^2\sin^2\theta=((1+x^2)\cos\theta+2x)^2$.
At $\varphi=\pi/2$ one has $\gamma=\beta/2-\pi/4<\theta-\pi/4$,
so $\sin(\gamma-\theta+\pi/4)<0$, giving the second alternative
of \eqref{real:phasecert}. Here $\dot r=0$, $\dot\theta=|m|$,
hence $\dot\varphi<0$. At $\varphi=-\pi/2$ and $c_\theta\le15/16$
the same argument gives $\dot\varphi>0$.

\paragraph{Near the negative real axis.}
Suppose $c_\theta\ge15/16$. Then
$\cos3\theta\le-495/1024$ gives $\re A<0$. We claim
\begin{equation}\label{real:turn}
 \varphi=0\quad\Longrightarrow\quad
 \partial_{\log r}\varphi>0 .
\end{equation}
Indeed $\beta=2\gamma>\pi$ implies
$\im Q=2r(a-Hr c_\theta)\sin\theta<0$. Thus $H>0$ and
$x=1/r<Hc_\theta/a\le a\le1/4$. Since
$\lambda_+\lambda_-=H$ and $\lambda_+\le2a$, we have $2c_\theta\lambda_\pm r>1$ for both signs.
Hence $|1+\lambda_\pm\ell|<\lambda_\pm r$ and
\[
 \frac{\partial_{\log r}\beta}{\sin\theta}
 =\sum_{\pm}\frac{\lambda_\pm r}{|1+\lambda_\pm\ell|^2}
 >\frac{2ax}{H}\ge\frac{2x}a .
\]
On the other hand,
\[
 \frac{\partial_{\log r}\gamma}{\sin\theta}
 =\frac{3Lx^5+9x^3(4c_\theta^2-1)-4Lc_\theta x^2}{|x^3A|^2}
 \le x\frac{(3/2)x^4+27x^2}{(1-3x^3-x^2/2)^2}<2x\le x/a ,
\]
using the value at $x=1/4$ to bound the increasing fraction.
This proves \eqref{real:turn}.

On entry into $c_\theta\ge15/16$ we have $\dot\theta\ge0$, hence
$\varphi\ge0$ under \eqref{real:phase}. Whenever $\varphi=0$ here,
$\dot\theta=0$ and $\dot r>0$, so \eqref{real:turn} gives $\dot\varphi>0$.
This prevents $\varphi$ from becoming negative in this region.
For $H=0$ entry is impossible since then $\beta<\pi$ and $\gamma>\pi/2$.
These signs prove \eqref{real:phase} for the full continuation.
Indeed, $|A|\ge r^3-Lr-3>0$, uniqueness prevents a finite-time
crossing of the real axis, and the speed is $O(r^{-3})$ at infinity.

\paragraph{Escape.}
If $r$ remained bounded it would increase to a finite limit.
The forward limit set of the $\ell$-flow would be locally invariant
by continuous dependence applied to fixed time translates of a
converging subsequence. It would have constant radius. In the open
upper half-plane this would require $\varphi=\pm\pi/2$ along an orbit,
excluded by the strict signs just proved. A real limit point would
be negative and an equilibrium, since the real axis is invariant.
Thus $Q=0$ there. As it is approached, $\varphi\ge0$ and
$\gamma\to\pi$, so $\beta\to2\pi$. This excludes $-1/\lambda_+$ since
the other factor tends to a positive number. When $H>0$ the remaining
candidate $u_*=-1/\lambda_-$ repels, as the derivative of the
$\ell$-field is $u_*Q'(u_*)/A(u_*)^2>0$. The squared distance to
$u_*$ increases in a punctured neighborhood, ruling out even
subsequential approach. Thus $r\to\infty$. This supplies the path
required in Section~\ref{real:ray}, with $\chi=O(r^{-3})$.

\paragraph{Five exact checks.}
Use $H=fa^2$, $f\in[0,1]$, $a\in[0,1/4]$. Modes 0 and 1 set
$p=s\min(1,r)/4$, $s\in[0,1]$, with $r\in[0,1]$ and $[1,9/4]$
respectively. In mode 0 divide the disk inequality by $y^2$
using the expansion of Section~\ref{neg:flow} at $d=0$ with the
same substitution $k^2\mapsto H$ for the earlier parameter.
Modes 2 and 3 set $s=1$ and cancel $r$ in
$\im(Q\overline{A^2})/r$ before testing the boundary slopes.
Mode 4 takes $x=1/r\in[0,4/9]$, $e=(s^2-1+2is)/(1+s^2)$,
$0\le s\le3/5$, which includes the required arc since $1/\sqrt3<3/5$.
Put $A_x=x^3A$, $Q_x=x^2Q$, $D_x=x^3D_A$. Multiply the conclusion
of \eqref{real:phasecert} by $|A_x|^2$ and use
\[
 \mathcal K=x^4\left(
 \alpha^2\frac{x(2x+Le)+Q_xD_x/A_x}{A_x^2}
 +3\alpha y(1-y)\re\frac{Q_x}{A_x^2}\right),\qquad y=(1+5x^3)^{-1}.
\]
These expressions extend to the artificial endpoints. The five
checks use scale $2^{38}$ and visit $4176,11760,166,272,3976$
nodes respectively.

\subsection{Arc certificates and coverage}\label{real:arcs}

We use the rational arcs of Section~\ref{neg:arc}, with Euler
derivative $D=r\,d/dr$, denominator $P=1+Er+Fr^2+dr^3+Jr^4$,
and numerator given through degree three by the product
$P(t+p_1r+p_2r^2+p_3r^3)$, with higher coefficients $n_4,\ldots,n_7$.
The arrays below are the files \texttt{taulukko.csv} in the indicated
directories, with entries divided by $10^5$. Each has two pairs of
parameter bounds followed by the arc data. All three programs test
the strict disk inequality, positivity of $P$ and $\alpha$, and
$\re(A^2m\overline Q)>0$ in the scaled expressions. In particular
the phase is unambiguous. In the first two charts, $0\le r\le1/2$
and $1/2\le r\le1$, use the same cancellations and tests as in
Section~\ref{neg:arc}. In the remaining charts set $x=1/r$ and
$x^2Q=\gamma Q_0$. The factor $\gamma$ is positive on every actual
path at finite $r$. It cancels in the phase derivative and is retained
in the modulus estimates. End faces with $\gamma=0$ are tested by
continuous extension. In every case the bounded amplitude and
$|A|\sim r^3$ give $\chi=O(r^{-3})$.

\paragraph{Two nonpositive roots.}
For $0\le k\le a$ and $0.21\le a\le1.05$, the 12 rows of
\texttt{reaali} use $a,w=H/a^2$ as parameters and data
\[
 t,\delta,C,E,F,d,J,P_*,L_*,U_*,X_*,U,V_0 .
\]
For $\xi=aw/2$ set
\[
 n_4=P_*J+\xi(L_*d+U_*+X_*w),\quad
 n_5=L_*J\xi,\qquad n_6=n_7=0.
\]
To handle the change of degree at $H=0$, write
\[
 \begin{aligned}
 d_0&=J+dx+Fx^2+Ex^3+x^4,\\
 M_0&=n_4+(p_3+Ep_2+Fp_1+dt)x+(p_2+Ep_1+Ft)x^2\\
    &\hspace{2em}+(p_1+Et)x^3+tx^4 .
 \end{aligned}
\]
Use $p=N_0/D_0$, $e=(-N_0+iD_0)/\sqrt{N_0^2+D_0^2}$ and
$m=1+i(D_0DN_0-N_0DD_0)/(N_0^2+D_0^2)$. The three remaining charts
are given below, with $x\le1/8$ in the last two.
\[
\begin{array}{c|cc|cc}
 \text{range} &N_0&D_0&\gamma&Q_0\\ \hline
 1/8\le x\le1&xM_0+n_5&xd_0&1&x^2+2axe+He^2\\
 z=\xi/x\le1&M_0+L_*Jz&d_0&x&x+2ae+2aze^2\\
 z=x/\xi\le1&zM_0+L_*J&zd_0&\xi&zx+2aze+2ae^2
\end{array}
\]
Here $z$ denotes an auxiliary ratio. The middle row uses independent
variables $a,z,x$ and $w=2xz/a$. The last uses $a,w,z$ and $x=\xi z$.
For differentiation $Da=Dw=0$, $Dx=-x$ and the two ratios satisfy
$Dz=z$ and $Dz=-z$ respectively. In particular $H=0$ is covered by
the middle row with $z=0$.

The first five parameter intervals cover $0.21\le a\le0.70$ with
$0\le w\le1$. On the remaining intervals $w_{\max}=1$ and
$4a_{\min}^3(1-w_{\min})\ge1$, so $4ak^2\le1$ suffices. For
$1.05\le a\le1.15$ the 10 rows of \texttt{silta} have parameters
$a,k^2$ with $H=a^2-k^2$ and the unchanged degree-seven numerator
formula of Section~\ref{neg:arc}. On each of the two $a$-intervals
five consecutive $k^2$-intervals cover $[0,1/(4a_{\min})]$.
The rational comparisons are checked by \texttt{reaali/peitto.py}.
The two \texttt{cert.cs} programs verify $12\cdot5$ and $10\cdot3$
charts respectively. All initial values $t$ are positive.
In particular at $(B,H)=(-2,1)$ the lifts end at $q$. No exclusion
at the finite nilpotent singularity is used.

\paragraph{Roots of opposite signs.}
For $0\le a\le1/2$, $a<k$, $k+0.9a\le0.95$, set $\beta=a/k$.
The four rows of \texttt{erimerkit} cover the boxes
\[
\begin{array}{c|cccc}
 k &[0,0.50]&[0.50,0.65]&[0.65,0.75]&[0.75,0.95]\\
 \beta &[0,1]&[0,1]&[0,0.80]&[0,0.33].
\end{array}
\]
Indeed $\beta\le(0.95/k-1)/0.9$, giving bounds $20/39$ and $8/27$
when $k\ge0.65$ and $k\ge0.75$ respectively. The data are
\[
 0,\delta_0,C,E_0,F_0,d_0,J_0,P_*,0,0,0,U,V_0 .
\]
Take $t=1/\sqrt3$, $(\delta,E,F,d,J)=(k^3\delta_0,kE_0,k^2F_0,
k^3d_0,k^4J_0)$ and $n_4=P_*J$, $n_5=n_6=n_7=0$. Since
$3t^2-1=0$ exactly, the coefficients $p_j$ for $1\le j\le3$
are $k^j$ times their values at $k=1$ with $\beta$ fixed.
Thus $p$ is rational in $y=kr$. For $x=1/r\le1$ the remaining
three charts are as follows.
\begin{itemize}
 \item For $y\le1$ take $y,\beta,x$ independent and put $k=xy$.
 Then $\gamma=x^2$ and $Q_0=1+2\beta ye+(\beta^2-1)y^2e^2$.
 \item For $w=1/y\le1$, multiply numerator and denominator by $w^4$.
 Now $x=kw$ and $x^2Q=k^2(w+(1+\beta)e)(w-(1-\beta)e)$.
 If $w\ge1-\beta$, use $k,s,w$ with $s=(1-\beta)/w$.
 Then $\gamma=k^2w$ and $Q_0=(w+(1+\beta)e)(1-se)$.
 \item If $w\le1-\beta$, use $k,\beta,s$ with $s=w/(1-\beta)$.
 Then $\gamma=k^2(1-\beta)$ and $Q_0=(w+(1+\beta)e)(s-e)$.
\end{itemize}
Here $Dk=D\beta=0$, $Dy=y$, $Dw=-w$ and the respective ratios have
$Ds=s$ and $Ds=-s$. Only boxes certified to be outside the specified
ranges are discarded. All 20 checks of \texttt{erimerkit/cert.cs}
succeed. Both complex paths end at $q$, although the real lift
stops at the positive root.

\begin{proof}[Conclusion of the proof of Proposition~\ref{real:thm}]
If $k\le a$, the small-parameter argument and the two tables cover
$a\le0.70$, and then $a\le1.15$ subject to $4ak^2\le1$.
For $0.70\le a\le1.15$ and $4ak^2>1$ we have
$k>1/(2\sqrt{1.15})>0.46$, so $6a+8k>7$.
Regions I and II suffice since $1.146^3>200/133$.
If $k>a$ and $a\ge1/2$, then $6a+8k>14a\ge7$.
For $a\le1/2$ region III and the last four rows cover the entire
range $k>a$. This exhausts the real roots for $B\le0$.
\end{proof}

\section{A positive and a negative root with positive sum}\label{sec:last}

Assume $B>0$, $H=-D_0<0$ and write
\[
 k=\sqrt{B^2/4+D_0},\quad b=B/(2k),\quad d=k(1+b),\quad
 e_-=k(1-b).
\]
The two roots are $d,-e_-$. We work throughout with a limiting set
$K$ as in Lemma~\ref{lem:limit}. The singularity at $(1/d,d)$ is
excluded by Lemma~\ref{lem:eigen}. The other affine singularity need
not be excluded locally.

\subsection{A tilted quadratic barrier}
For $d\ge7/10$ let $t=\min(B,7/10)$ and choose
\[
 s=\tfrac{39}{100}+t/5,\quad p=\tfrac25-t/4,\quad
 v_1=\tfrac{18}{25}+t/2,\quad m=\tfrac{93}{100}-t/4,\quad c=B-s .
\]
In coordinates $\ell=x+iy,\ z=U+iV$ use
\[
 G=U-x^2-py^2+v_1x-c .
\]
Along \eqref{eq:infty} choose $x$ real, large in absolute value, with
$x(\re w_0+v_1)\ge0$. This gives $G=x(\re w_0+v_1)+s+O(1/|x|)>0$.
At the negative root, $G=-e_--e_-^{-2}-v_1/e_--c<0$ since
$e_-+e_-^{-2}\ge1$ and $c\ge-39/100$. Thus $K\cap\{G\ge0\}$ in
the chart contains no zero. For $G\ge0$ one has
$U\ge\min(1,p)|\ell|^2-v_1|\ell|+c$, giving strict decrease of
$|\ell|^2$ on sufficiently large circles.

On $G=0$, differentiation gives
\[
 \dot G=V^2+(2px+v_1)yV+D_0-x+v_1+(s+(1+p)y^2)U .
\]
Set $r_0=1+p-p^2>0$, $x_0=(1+sv_1)/(2s)$,
$x_1=((1+2p)v_1+m)/(2r_0)$ and
\begin{align*}
 P_1&=4p(1+p)s-m^2,\\
 P_2&=4r_0s\big((1+p)B-s-v_1^2/4+mx_0\big)
           -s((1+2p)v_1+m)^2,\\
 P_3&=4s\big(D_0+s(B-s)\big)-(1-sv_1)^2 .
\end{align*}
Substitution for $U$ and completion of squares give
\begin{align*}
 \dot G={}&(V+(px+v_1/2)y)^2+
 s\left(x-x_0+\frac{m}{2s}y^2\right)^2+\frac{P_1}{4s}y^4\\
 &+\left(r_0(x-x_1)^2+\frac{P_2}{4r_0s}\right)y^2+\frac{P_3}{4s}.
\end{align*}

Keeping the chosen coefficients fixed, the three expressions are
nondecreasing in $B,D_0$. Use $B=t$ and $D_0=49/100-7t/10$ to
obtain lower bounds $P_i^*(t)$, since $D_0=d(d-B)$ if $B=t$ and
$D_0>0$ otherwise. Here are the coefficients in ascending order of
$d_i(1+u)^{n_i}P_i^*(7u/(10(1+u)))$. The apparent denominator
in $P_2$ cancels in $s x_0$. Although $P_2^*$ has degree five, we
take $n_2=6$ so that the extra factor $1+u$ makes every coefficient
positive.
\begin{center}\small
\begin{tabular}{@{}rrrl@{}}
\toprule
$i$ & $n_i$ & $d_i$ & Coefficients\\
\midrule
1&3&20000&174, 3476, 3245, 286\\
2&6&800000000&13154592, 7413536, 2170080, 142818883,\\
 &&&291880494, 206684881, 49712134\\
3&4&100000000&987536, 6118576, 7810743, 3280762, 360959\\
\bottomrule
\end{tabular}
\end{center}
All entries are positive, including the leading coefficients which
give the signs at $t=7/10$. Thus $\dot G>0$. Cut the set by a
sufficiently large disk in $\ell$ containing the initial point.
The result is compact since $K$ avoids $q$. Lemma~\ref{lem:sector}
gives the contradiction.

\subsection{Small positive root}
For $d\le7/10$ use the positive ray only up to $r_e=1/d$. In the
interior $Q=(1-dr)(1+e_-r)>0$ and $A>2$ since $B<d$.
Set $P=B(D_0+2B^2/9)=2k^3b(1-b^2/9)\le2(7/10)^3<1$.
The polynomial \eqref{eq:raypoly} becomes
\[
 F=1-P+3D_0r^2+2r^3+
 \tfrac29 r^2\big((r^2-3B/2)^2+3B^2/4\big)>0 .
\]
Lemma~\ref{lem:ray} therefore applies with the excluded finite endpoint.

For the other two lifts use the first five rows of
\texttt{viimeinen/taulukko.csv} in the negative-parameter directory.
Divide each integer by $10^5$. The columns are
\[
 k_-,k_+,b_-,b_+,0,\delta_0,C,E,F_0,d_0,J,P_*,L_*,U_*,X_*,U_6,V_0.
\]
The first four $k$ intervals are $[0,.35],[.30,.52],[.50,.60],
[.60,.68]$, with $0\le b\le1$. The fifth is $[.68,.75]$ with
$0\le b\le.68$. This last box is larger than needed. Indeed,
$k\ge.68$ and $d\le.70$ imply $b\le.70/.68-1=1/34$.
Rows beyond the fifth are redundant.

Put $t=1/\sqrt3,\ y=kr$. In \eqref{eq:jet} calculate $p_{1,0},p_{2,0}$
using $B=2b,\ H=b^2-1$ and set
\[
 p_{3,0}=\delta_0-
 \frac{\lambda(36\lambda^2-12H)t^2+\lambda(H-\lambda^2/2)}
      {3\sqrt{1+t^2}},\qquad \lambda=2b/3,\quad H=b^2-1
\]
in this formula only. The term $3t^2-1$ vanishes exactly. Define
\[
 P_0=1+Ey+F_0y^2+d_0y^3+Jy^4+JL_*(1-b)y^5.
\]
Let $M_0$ be the truncation through degree three of
$P_0(t+\sum_{j=1}^3p_{j,0}y^j)$, plus
$J(P_*+X_*(1-b))y^4+JL_*U_*(1-b)y^5$.
Use $p=M_0/P_0$ in Lemma~\ref{lem:start} with the actual coefficients
$B=2kb,\ H=k^2(b^2-1)$. Indeed $p_j=k^jp_{j,0}$ in the variable $r$.
Take
\[
 z_*=\frac{V_0r^3}{1+V_0r^3},\qquad
 \alpha=3-\frac{Cr^3}{1+Cr^3}-U_6z_*(1-z_*).
\]
The amplitude uses $r$, whereas the angle uses $kr$. Here the
subscript in $U_6$ labels a table entry. The factor $z_*$ is cubic,
so $Dz_*=3z_*(1-z_*)$.

The closed-box calculation in \texttt{viimeinen/cert.cs} verifies
positive denominator, $\alpha>0$, $\re W>0$ and \eqref{eq:margin}
on each row. Here and below a strict sign at a vanishing scale
means the strict sign of the desingularized expression of
Section~\ref{sec:cert}. For clarity we give the charts specific to
these rows. On $0\le r\le1/2$ and $1/2\le r\le1$ use the direct
variable. At the origin the numerator of
$(p-t-p_1r-p_2r^2)/r^3$ is computed by polynomial subtraction before
division. For $x=1/r\le1$ write $w=1/y$ and $x^2Q=\gamma Q_0$.
With $e=\ell/r$ the three overlapping charts are
\[
\begin{array}{c|c|c|l}
 \text{range}&\text{substitution}&\gamma& Q_0\\ \hline
 y\le1&k=xy&x^2&1-2bye+(b^2-1)y^2e^2\\
 1-b\le w\le1& b=1-sw,\ x=kw&k^2w&(w-(1+b)e)(1+se)\\
 w\le1-b&w=s(1-b),\ x=kw&k^2(1-b)&(w-(1+b)e)(s+e)
\end{array}
\]
The last two rows multiply numerator and denominator by $w^4$
and $sw^4$, respectively. For differentiation at fixed $k,b$,
$Dw=-w$, with $Ds=s$ in the second row and $Ds=-s$ in the third.
The factors $\gamma$ are positive on the actual paths. They drop
out of the phase derivative and are retained in magnitude estimates.
The five charts cover all positive radii. The code verifies all ten
input rows in 50 parts. The auxiliary script \texttt{last\_arc.py}
checks the scaled polynomial and derivative identities independently.

Both lifts end at $q$ by the endpoint test. Here $Q$ has a positive
zero $1/d$, so we allow $z_0$ to be real. Put
$\omega=(-1+i\sqrt3)/2$. Lemmas~\ref{lem:disk} and~\ref{lem:ray}
give the three \emph{strict} inequalities
\[
 \re\big(\xi(z_0-2B/3)\big)<0,\qquad
 \xi\in\{1,\omega,\overline\omega\}.
\]
Their left sides sum to zero since $1+\omega+\overline\omega=0$.
This contradiction proves stability for the last region.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:plane}]
The four ranges in the introduction exhaust $\R^2$. The proofs in
Sections~\ref{pos:main}, \ref{neg:main}, \ref{real:main} and this
section include the shared boundaries. The finite computations used
in these arguments are specified in Section~\ref{sec:cert}.
\end{proof}

\section{Uniform width at infinity}\label{sec:width}

\begin{proof}[Proof of Theorem~\ref{thm:tube}]
All triples of the five-parameter family have isolated singularities.
On $v=0$ only $q$ is singular. In the chart $v=1$
a singularity must have $\ell\ne0$, $z=P\ell+1/\ell$ and
\[
 -D\ell^2-A\ell-H-(z-\ell^2-B)z=0 .
\]
Substitution and multiplication by $\ell^2$ give a polynomial with
constant term $-1$. Thus the parameter map into the foliation space
is continuous everywhere, and the set of parameters failing stability
is closed.

Suppose a sequence of such parameters approaches the stated real
plane in maximum distance. A bounded subsequence would contradict
Theorem~\ref{thm:plane}. Hence $R=\max(|B|,\sqrt{|H|})\to\infty$.
In the coordinates $(u/\sqrt R,v,w/R)$, divide the new field by $R$.
Dropping the indices, this yields
\[
 (Pu^2/\sqrt R+v^2/R^{3/2},\
 vw+u^2+(B/R)v^2,\
 -Du^2/R-Auv/R^{3/2}-(H/R^2)v^2).
\]
After passage to a subsequence the limit is
\[
 (0,T,-\eta v^2),\qquad T=vw+u^2+\beta v^2,\qquad
 \max(|\beta|,\sqrt{|\eta|})=1.
\]
If $\eta\ne0$, a singularity off $u=0$ would have proportionality
factor zero and hence $v=0$, then $u=0$. On $u=0$ the invariant-line
case of \eqref{eq:reduced} gives isolation and stability. This again
contradicts closedness of the failure set in the foliation space.

Suppose $\eta=0$. The triple now vanishes along the conic $T=0$,
so stability cannot simply be applied to this limit.
Each rescaled model still has an isolated singularity at $q$.
Choose a counterexample triple within $1/j$ of the $j$th rescaled
triple, sufficiently close to have a zero $q_j$ within $1/j$ of $q$.
Indeed in $w=1$ the second affine component has $v$-derivative one
at $q$. Solve its zero graph and use Rouch\'e's theorem on the first
component on that graph. This is a separate choice for each $j$,
using openness of the quotient map. Pass to a Hausdorff limit
$K$ of corresponding compact regular leaf closures $K_j$.

We claim that $K\subset\{T=0\}$. At $e=[0:1:0]$ the linearization
of the limiting field is $-\beta I$, with $\beta\ne0$.
Multiplication by $1/\beta$ gives a uniformly contracting ball
around the continued simple zero of each sufficiently late field.
In fact the derivative of squared distance to this zero is at most
minus that squared distance in a ball of fixed radius. Closedness
and saturation therefore exclude $e$ from $K$. Off the conic and
$e$, the limiting field is regular and $K$ is saturated by continuous
dependence. Its leaves there are lines through $e$ with $e$ and
finitely many intersection points deleted, since $T(e)\ne0$.
Each is connected with $e$ in its closure. This proves the claim.
Every $K_j$ meets $v=0$, whence $q\in K$ by intersection with the conic.

In $w=1$ take coordinates $t=u,\ y=T(u,v,1)$ near $q$.
The limiting field is $(0,(1+2\beta v)y)$. In a small closed
bidisk about $q$ the $y$-coordinates on $K_j$ tend uniformly to zero.
For large $j$ the projection of $K_j$ in the bidisk onto the open
$t$-disk is onto. It is nonempty since $q\in K$, and relatively closed
since $K_j$ avoids the $y$-boundary. It is open by the open mapping
theorem on leaf disks. Indeed a constant $t$ on such a disk would
give an invariant projective line by analytic continuation. The
restriction to that line is a nonzero section of
$T\PP^1(1)=\mathcal O(3)$ and has a zero. The regular part of the
line is connected, contradicting closedness and regularity of $K_j$.

Write $q_j=(t_j,y_j)$ and choose a point of $K_j$ over $t_j$.
In variables $x=t-t_j,\ z=y-y_j$, shrinking the fixed bidisk if
necessary, convergence of derivatives and vanishing at $q_j$ give
\[
 |\dot x|\le (|x|+|z|)/10,\qquad
 |\dot z-z|\le (|x|+|z|)/10 .
\]
Initially $x=0,\ z\ne0$. At $|x|=|z|>0$ the upper derivative of
$|x|$ is at most $|z|/5$ while $d|z|/ds\ge4|z|/5$.
Thus the cone $|x|\le|z|$ is forward invariant, and the latter
growth bound holds throughout it. Before leaving the bidisk
the orbit reaches a small fixed $|z|=\rho>0$. This contradicts
uniform convergence of $y$ to zero on the indicated part of $K_j$.
\end{proof}

For example, set $P=D=0$ and take $B,H$ real. Then
$0<|A-1|<\delta$ gives a family of stable models with Milnor number
four, since the first component on the local zero graph begins with
$(1-A)u^4$. The theorem supplies no claim for all values of $A$.

\section{Verification of the inequalities}\label{sec:cert}

The finite calculations certify signs on continua. All parameter
tables are interpreted as rational numbers. The curves themselves
need not have rational coefficients. For instance $1/\sqrt3$ is
enclosed after using its exact quadratic identity. An algebraic
identity used for cancellation is applied before interval evaluation.

\subsection{Box arithmetic}
For a closed box in $n$ real variables the affine calculations enclose
each scalar in the form
\[
 c+\sum_{i=1}^n d_i X_i+[-e,e],\qquad |X_i|\le1,\qquad
 R=\sum |d_i|+e .
\]
The same $X_i$ represent the independent coordinates throughout the
box. The coefficients are signed integers in units $2^{-b}$.
Strict positivity is asserted only when $c-R>0$. Endpoints are
rounded outwards. For two inputs with subscripts 1 and 2, the product
has center $c_1c_2$, linear coefficients $c_1d_{2i}+c_2d_{1i}$ and,
before rounding, error at most
\[
 |c_1|e_2+|c_2|e_1+R_1R_2.
\]
Rounding the center and $n$ coefficients costs at most $n+1$ units,
plus one if the error bound itself is rounded down. Complex products
are pairs of real calculations. In the $\sqrt3$ representation the
imaginary coordinate is divided by $\sqrt3$, so the real product
contains the factor $-3$. Derivatives are propagated by the product,
quotient and chain rules.

For an input $X$ with lower bound $l=c-R>0$ the two implementations
of reciprocals and square roots use the following bounds.
\begin{enumerate}
\item For $f(x)=1/x$ or $\sqrt x$, enclose $|f'(c)|$ in
$[m_-,m_+]$ by outward rounding. Use the signed lower magnitude
for the linear terms and include
\[
 m_+(e+R^2/d)+(m_+-m_-)R
\]
in the error, besides rounding. Here $d=l$ for the reciprocal and
$d=c$ for the square root. Indeed the respective absolute remainders
for $c+u$ are $u^2/(c^2(c+u))$ and
$u^2/(2\sqrt c(\sqrt{c+u}+\sqrt c)^2)$.
For the second remainder use $(\sqrt{c+u}+\sqrt c)^2\ge c$.
Integer square root bounds are checked by squaring.
\item Alternatively, for an affine candidate $Y$ use the residual
bounds
\[
 |1/X-Y|\le |1-XY|/l,\qquad
 |\sqrt X-Y|\le |X-Y^2|/\inf Y \quad(\inf Y>0).
\]
Here the right sides use enclosure arithmetic. In particular a
floating-point estimate used to choose a candidate cannot by itself
certify a sign.
\end{enumerate}
The fixed-point C\# programs use checked integer operations with
128-bit intermediates. Overflow, an undecided denominator or insufficient sign
margin cannot give a successful terminal box. A box is bisected,
rejected as provably outside the domain, or the run fails. Both
children contain the common dividing face. A depth limit never
substitutes for a positive lower bound. Induction on each finite
subdivision tree therefore gives the asserted signs.

\subsection{Removing zeros at the initial point}
For the angular graphs of Lemma~\ref{lem:start}, the implementations test
$\re T>0$ and $4\re S(\re T-\re S)>(\im T-2\im S)^2$.
Indeed,
\[
 (\re T)^2-|T-2S|^2=
 4\re S(\re T-\re S)-(\im T-2\im S)^2 .
\]
If this is positive, $\re S$ and $\re T-\re S$ have the same
strict sign. Thus $\re S>0$ is then equivalent to $\re T>0$,
giving \eqref{eq:margin} even after a common positive rescaling. Direct interval evaluation at $r=0$ would lose
the cancellation. With $A'=dA/d\ell$ the first entry in
\eqref{eq:control} satisfies
\[
 R_0-\frac29=\frac{\ell^3}{A^3}
 \left(-1-3\lambda H+6\lambda^3+(3H-6\lambda^2)\ell^2
       -2(1-\lambda\ell)\ell^3-\tfrac29\ell^6\right).
\]
For the phase write $Y=(1-\lambda\ell)^2\overline Q$ as before.
Then $W=9mY+r^3(6(1-\lambda\ell)+r^3e^3)e^3m\overline Q$.
The exact expression for $v^2\im(mY)$ is the expansion in
Lemma~\ref{lem:start} with remainder
\[
 r^3\big((2\lambda H-3\lambda^3)v+M p'\big),\quad
 M=(\lambda^2+H)(p^2-1)/v^2+6\lambda^2+
       (2\lambda H+3\lambda^3)pr/v+\lambda^2 H r^2 .
\]
Remove the first two powers by forming the rational differences
$P_1=(p-t)/r,\ P_2=(P_1-p_1)/r,\ P_3=(P_2-p_2)/r$
through polynomial cancellation. For $v$ the two differences are
$V_1=P_1(p+t)/(v+v_0)$ and $V_2=(2tP_2+P_1^2-V_1^2)/(2v_0)$.
Use $v=v_0+r t p_1/v_0+r^2 V_2$ and
$p'=p_1+2p_2r+r^2(3P_3+rP_3')$. Thus $\im W/r^3$ and its
Euler derivative are regular. With $u=\im W/\re W$ one uses
$D\phi=Du/(1+u^2)$ and rationalizes $1-\re\rho$ and
$1-\re\sqrt\rho$ by their imaginary parts squared. This allows
evaluation of $S,T$ divided by $Cr^3/(1+Cr^3)$ up to the endpoint.
The reversed charts at infinity likewise use only continuous
extensions of the scaled expressions. A successful test at an
auxiliary boundary is used only for the actual paths in its domain.

\subsection{Reproducibility}
The companion package
\href{https://github.com/nuuttikuosa/mathematics-research-artifacts/tree/quadratic-mu5-v1.2.0/quadratic-mu5-reproducibility}{\texttt{quadratic-mu5-v1.2.0}}
contains the exact tables, subdivision programs, reference logs
and algebra checks. Its \texttt{CALCULATIONS.md} maps the formulas
to inputs and verification routines. For \eqref{pos:bernstein},
\texttt{bernstein.py} in the package root checks the six rectangles
for coverage, the coefficient signs and the rational witness.
The table lists entry points relative to two
directories. We denote the nonnegative-parameter directory
\texttt{B21\_B22\_VALIOSA\_20261231} by $+$. The negative-parameter
directory \texttt{B21\_B22\_NEGATIIVINEN\_20261231}, denoted by $-$,
also contains the last quadrant.

\begin{center}\small
\begin{tabular}{@{}cll@{}}
\toprule
 & Test & Entry point or data\\
\midrule
$+$& Real ray and rational paths & \texttt{oma/tarkista.ps1}\\
$-$& Seven further paths & \texttt{polku/tarkista.ps1}\\
$-$& Rational barrier and coverage & \texttt{este/peitto.py}, \texttt{peitto.py}\\
$-$& Flow and outer charts & \texttt{kulma/fast.cs}, \texttt{kulma/wide.cs}\\
$-$& Arc and pole paths & \texttt{kaari/check.cs}, \texttt{napa/nap.cs}\\
$-$& Real roots near the origin & \texttt{kulma/real.cs}\\
$-$& Two groups of real-root arcs & \texttt{reaali/}, \texttt{silta/}\\
$-$& Opposite signs & \texttt{erimerkit/}, \texttt{viimeinen/}\\
\bottomrule
\end{tabular}
\end{center}

Run \texttt{python -B run\_checks.py} from the package root.
The reproduction environment used Python 3.12, SymPy 1.14,
mpmath 1.3 and PowerShell 7.7 with .NET integer support.
The options \texttt{--archive} and \texttt{--source}, each followed
by a file path, verify the exact submission archive and the manuscript
source, respectively. The driver also runs auxiliary checks, including a second
construction for the conjugate-root rectangle. Node counts include
internal nodes. The table in Section~\ref{pos:ray} counts
coefficients in the three radial intervals. The rational and integer certificates are
the computational inputs to the proof. Separate comparisons at
selected points serve to detect transcription errors.

\begingroup
\small
\raggedright

\endgroup
\end{document}